\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[hmargin=0.95in,vmargin=0.85in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\bv}{\mathbf{e}}            
\newcommand{\Edges}{\mathcal{T}}        
\newcommand{\Lis}{\mathcal{L}}          
\newcommand{\rect}[2]{[#1,#2]}
\newcommand{\Digits}{\mathcal{S}}         
\newcommand{\Rel}{\mathcal{N}}          
\newcommand{\Pairs}{\mathcal{P}}        
\newcommand{\marg}{\mathcal{A}}         
\newcommand{\hyp}{\mathcal{K}}          
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\dec}{dec}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\ev}{ev}

\newcommand{\leanstatus}{ Theorems~\ref{thm:count}, \ref{thm:chi} and~\ref{thm:completion} and Corollary~\ref{cor:prescribed} have also been proved formally, for all finite groups, in the proof assistant Lean~4 with its library Mathlib. The only difference is that Theorem~\ref{thm:count} is proved there for $n\ge n_0$; for the smaller groups we rely on the theorem quoted from \cite{EMM}. The formal proof has the same steps as Sections~\ref{sec:reductions} to~\ref{sec:groups}, with changes in the details. Not formalized are Lemma~\ref{lem:sigma}, which expresses the condition $\sigma=0$ by the Sylow $2$-subgroups, the values in Table~\ref{tab:values} for $n\ge7$, and the remarks in Section~\ref{sec:remarks}. The formal statements are in the files \path{Statement.lean} and \path{StatementMain.lean} in the folder \path{group-transversals/lean} of the repository.}
\newcommand{\programsplace}{The programs and their results are in the repository \url{https://github.com/emmavine/asymptotic-combinatorics}, in the folder \path{group-transversals/article/program}.}

\pdftrailerid{}
\hypersetup{pdftitle={Decompositions of group tables into transversals, and their chromatic number},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Decompositions of group tables into transversals]{Decompositions of group tables into transversals,\\ and their chromatic number}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Let $G$ be a finite group of order $n$, and let $\sigma$ be the sum of the images of all its elements in the abelianization. If $\sigma\ne0$, the multiplication table of $G$ has no transversal. We show that if $\sigma=0$, the number of partitions of the table into $n$ transversals is $((1+o(1))n/\e^3)^{n^2}$, uniformly over all groups of order $n$; this is the largest possible value for a Latin square of order $n$, up to the term $o(1)$. For instance, this holds for the table of $\mathbb Z_n$ with $n$ odd. We also show that for large $n$ the cells of the table can be coloured with $n$ colours if $\sigma=0$, and with $n+2$ but not with $n+1$ colours if $\sigma\ne0$, so that two cells of the same colour never share a row, a column or a symbol. This confirms, for all large group tables, a conjecture of Besharati, Goddyn, Mahmoodian and Mortezaeefar and of Cavenagh and Kuhl. Both results follow from a theorem on the completion of partial decompositions with prescribed missing rows, columns and symbols. The only obstruction is a balance condition in the abelianization. These results have been formally verified in Lean for large $n$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Results}\label{ss:results}
The multiplication table of a finite group $G$ of order $n$ is a Latin square: its rows and columns are indexed by $G$, and the cell $(x,y)$ contains the symbol $xy$. A \emph{partial transversal} is a set of cells no two of which share a row, a column or a symbol; a \emph{transversal} is a partial transversal with $n$ cells. Let $\dec(G)$ be the number of partitions of the $n^2$ cells into $n$ transversals. Such partitions correspond to orthogonal mates: a Latin square orthogonal to the table is a partition into transversals whose parts are named by $n$ symbols, so there are $n!\dec(G)$ of them.

Let $H$ be the abelianization of $G$, written additively, let $\pi\colon G\to H$ be the projection, and let
\[
 \sigma=\sigma(G)=\sum_{g\in G}\pi(g).
\]
If the table has a transversal, then summing $\pi(x)+\pi(y)=\pi(xy)$ over its cells gives $2\sigma=\sigma$, so $\sigma=0$. The condition $\sigma=0$ is that of Hall and Paige: the Sylow $2$-subgroups of $G$ are trivial or not cyclic (Lemma~\ref{lem:sigma}). It is known that it is also sufficient for the existence of a transversal \cite{HP,EMM}, and then the translates of one transversal form a partition. We count all partitions.

\begin{maintheorem}\label{thm:count}
There is an absolute constant $c>0$ such that for all finite groups $G$ of order $n$ with $\sigma(G)=0$
\[
 \log\dec(G)=n^2\bigl(\log n-3+O(n^{-c})\bigr).
\]
\end{maintheorem}

So $\dec(G)=((1+o(1))n/\e^3)^{n^2}$, uniformly over the groups with $\sigma=0$. This applies for instance to $\Z_n$ for odd $n$, to $\Z_2^d$ for $d\ge2$ and to all perfect groups. The upper bound holds for every Latin square of order $n$ \cite{BDS}. Note that the error term is in the exponent: we do not obtain an asymptotic formula for $\dec(G)$.

The \emph{chromatic number} $\chi(G)$ of the table is the smallest number of partial transversals into which the cells can be partitioned.

\begin{maintheorem}\label{thm:chi}
There is $n_0$ such that for all groups $G$ of order $n\ge n_0$
\[
 \chi(G)=\begin{cases}n&\text{if }\sigma(G)=0,\\ n+2&\text{if }\sigma(G)\ne0.\end{cases}
\]
In both cases the number of partitions into $\chi(G)$ partial transversals is $\exp\bigl(n^2(\log n-3+O(n^{-c}))\bigr)$.
\end{maintheorem}

Both theorems follow from a result on decompositions with prescribed gaps. Let $A,B,C$ be three disjoint copies of $G$, for the rows, the columns and the symbols. We call the elements of $A\cup B\cup C$ \emph{names}, and we regard a cell as the triple of its three names. Put $\sgn(v)=1$ for $v\in A\cup B$ and $\sgn(v)=-1$ for $v\in C$. So $\sum_{v\in e}\sgn(v)\pi(v)=0$ for every cell $e$.

\begin{maintheorem}\label{thm:completion}
Let $K\ge0$ be an integer. Let $G$ be a group of order $n$, let $E$ be a set of cells of its table, and for every name $v$ let $\kappa_v$ be the number of cells containing $v$ which are not in $E$. Let $I$ be a set of $n$ indices, and for $i\in I$ let $U_i$ be a set of names. Suppose that
\begin{equation}\label{eq:gaps}
 |U_i\cap A|=|U_i\cap B|=|U_i\cap C|\le K\quad(i\in I),\qquad |\{i\in I:v\in U_i\}|=\kappa_v\le K\quad(v\in A\cup B\cup C).
\end{equation}
If $n\ge n_0(K)$, then $E$ can be partitioned into partial transversals $F_i$ $(i\in I)$ such that $F_i$ covers exactly the names outside $U_i$, if and only if
\begin{equation}\label{eq:balance}
 \sum_{v\in U_i}\sgn(v)\pi(v)=\sigma\qquad\text{for all }i\in I.
\end{equation}
In this case the number of such families $(F_i)$ is $\exp\bigl(n^2(\log n-3+O_K(n^{-c}))\bigr)$, where $c>0$ is absolute.
\end{maintheorem}

The conditions \eqref{eq:gaps} on the numbers of gaps are clearly necessary, apart from the bound $K$; and \eqref{eq:balance} says that the names which $F_i$ has to cover have the signed sum $0$, which is necessary since every cell has the signed sum $0$. So the theorem says that there is no other obstruction. The sets $U_i$ need not consist of cells of the table; this freedom is what gives Theorem~\ref{thm:chi}.

\begin{maincorollary}\label{cor:prescribed}
Let $K$ be fixed, let $\sigma(G)=0$, and let $F^0_i$ $(i\in I)$ be disjoint partial transversals with at most $K$ cells each, such that every name lies in at most $K$ cells of their union. If $n\ge n_0(K)$, there are $\exp(n^2(\log n-3+O_K(n^{-c})))$ partitions of the table into transversals $F_i\supseteq F_i^0$.
\end{maincorollary}

These statements are asymptotic in a strong sense. With the exponents chosen below, the proofs need for instance that $n^{6.4\cdot10^{-10}}$ is larger than $(\log n)^3$, so $n$ must have more than ten billion digits. We have not tried to improve the exponents. They say nothing about small groups; some exact values are given in Section~\ref{sec:remarks}.

\subsection{What was known}\label{ss:known}
\emph{Transversals.} Hall and Paige \cite{HP} proved that a group with a transversal has $\sigma=0$, and conjectured the converse, which was proved in 2009 by Wilcox, Evans and Bray, see \cite{EMM}. Eberhard, Manners and Mrazovi\'c \cite[Theorem~1.2]{EMM} proved much more: if $\sigma=0$, the table has $(\e^{-1/2}+o(1))\,|H|\,n!^2/n^n$ transversals. M\"uyesser and Pokrovskiy \cite{MP} gave a combinatorial proof for large groups, which also applies to random-like subsets of the group. These results concern single transversals. The number of partitions obtained from them by translation is only exponential in $n\log n$.

\emph{Partitions of Latin squares.} Boyadzhiyska, Das and Szab\'o \cite{BDS} proved the upper bound $((1+o(1))n/\e^3)^{n^2}$ for the number of partitions of any Latin square of order $n$ into transversals. They asked for an explicit Latin square of order $n$ with at least $n^{\Omega(n^2)}$ orthogonal mates \cite[Problem~1]{BDS}, and suggested to look at the tables of the abelian groups with $\sigma=0$. For every $n\not\equiv2\pmod4$ there is such a group: $\Z_n$ if $n$ is odd, and $\Z_2\times\Z_{n/2}$ if $4$ divides $n$. So Theorem~\ref{thm:count} answers this question for all large $n\not\equiv2\pmod 4$, with the optimal constant. If $n\equiv2\pmod4$, no group table of order $n$ has a transversal.

Bowtell and Montgomery \cite{BM} proved that almost every Latin square can be partitioned into transversals. Tang and Zhao \cite[Section~8]{TZ} asked for the lower bound corresponding to \cite{BDS} for almost every Latin square. This was proved a few days before the present paper was written by Hou and Zhang \cite[Corollary~1.4]{HZ}, as an application of a general criterion for regular hypergraphs \cite[Theorems~2.2 and~2.3]{HZ}.

\emph{Chromatic number.} Besharati, Goddyn, Mahmoodian and Mortezaeefar \cite{BGMM} conjectured that every Latin square of order $n$ has chromatic number at most $n+1$ if $n$ is odd and at most $n+2$ if $n$ is even; according to \cite{GHM}, Cavenagh and Kuhl made the same conjecture independently. For group tables, the theorem of Wilcox, Evans and Bray mentioned above gives that $\chi(G)=n$ if $\sigma=0$, and that $\chi(G)\ge n+2$ otherwise, see \cite[Theorem~1.5]{GHM}. Goddyn, Halasz and Mahmoodian \cite{GHM} proved that $\chi(G)=n+2$ for abelian groups with $\sigma\ne0$; for the other groups they have an upper bound of the form $\frac32n$. Shokri and Akbari \cite{SA} recently treated the dihedral groups of order $2m$ with $m$ odd. Theorem~\ref{thm:chi} settles the remaining group tables of large order, and so confirms the conjecture for all large group tables. As far as we know, Theorems~\ref{thm:count} and~\ref{thm:completion} and Theorem~\ref{thm:chi} for the other groups are new.

\subsection{Method, and relation with earlier work}\label{ss:method}
The architecture of the proof is not new. As in \cite{BM} and \cite{HZ}, we reserve in advance a small random part of the cells and of the places in the $n$ classes, and we install in the classes a small structure which can later be modified. Then we assign almost all cells by a random greedy procedure, and count its outcomes. Finally we assign the remaining cells with the help of the reserves, and we repair the resulting defects with the structure installed at the beginning. Since the cells assigned by the greedy procedure are never moved, the number of outcomes gives the lower bound. In \cite{HZ}, as here, the greedy procedure is preceded by a correction of the weights with an explicit inverse of the incidence map. We do not use any statement of \cite{BM} or \cite{HZ}.

What is different is the repair. In \cite{HZ} it is made with exchanges between two classes which move one name $x$ from the first class to the second, and one name $y$ of the same kind back. Condition (H4) of \cite{HZ} requires many such exchanges for every pair $x,y$. In a group table, summing the labels $\pi$ over the cells which are exchanged shows that $\pi(x)=\pi(y)$. So this condition fails as soon as $H$ is not trivial, and in an abelian group there is no such exchange at all with $x\ne y$. We use instead exchanges which move $O(\log n)$ names at the same time, with total label $0$. The two main points are the following.
\begin{itemize}
\item There is a sparse list of such exchanges, fixed before the defects are known, from which every possible family of defects can be repaired (Theorem~\ref{thm:labels}). The proof splits labels into binary digits, as one does when adding numbers, and repairs the carries.
\item Each exchange can be realised in the table by paths which avoid all forbidden names and cells (Lemma~\ref{lem:paths}). In an abelian group we give explicit paths of bounded length. For other groups we use a random walk on pairs, which appears in \cite{EMMq}, and whose only eigenvalues are $0$ and $\pm1/d$, where $d$ runs over the dimensions of the irreducible representations.
\end{itemize}
Sections~\ref{sec:closing} to~\ref{sec:proof} contain the complete proof for abelian groups. Everything in them holds for all groups, except the proof of Lemma~\ref{lem:paths}, which is given for general groups in Section~\ref{sec:groups}.

\subsection{How the paper has been checked}\label{ss:status}
The proofs are self-contained, except for standard facts. They have not been checked by a human expert; see the declaration at the end.\leanstatus

\section{Notation, and proofs of the other results from Theorem~\ref{thm:completion}}\label{sec:reductions}

\subsection{Notation}\label{ss:notation}
Let $G$ be a group of order $n$, and let $H$, $\pi$ and $\sigma$ be as in the introduction. The elements of $H$ are called \emph{labels}. Put $b=n/|H|$; each label is the label of exactly $b$ names of each of the three kinds $A,B,C$. The names in $A\cup B$ are called \emph{vertices}, and $A$ and $B$ are the two \emph{sides}. The names in $C$ are called \emph{colours}.

A \emph{cell} is a triple $e=\{x,y,z\}$ with $x\in A$, $y\in B$, $z\in C$ and $xy=z$ in $G$. Let $\Edges$ be the set of the $n^2$ cells. Two names of different kinds lie in exactly one common cell, and each name lies in $n$ cells. Two cells \emph{meet} if they have a common name; then they have only one. So a cell is an edge of the complete bipartite graph with sides $A$ and $B$, and the colours form a proper edge-colouring of this graph by $n$ perfect matchings. We say that a set of cells is a \emph{matching} if no two of them meet, that is, a partial transversal; and that it is \emph{rainbow} if its cells have distinct colours. For a set $Q$ of cells and a name $v$ let $d_Q(v)$ be the number of cells of $Q$ which contain $v$, and let $V(Q)$ be the set of vertices and $C(Q)$ the set of colours in the cells of $Q$. For a cell $e=\{x,y,z\}$
\begin{equation}\label{eq:label}
 \pi(x)+\pi(y)=\pi(z).
\end{equation}

Throughout, $I$ is a set of $n$ indices, and $c$, $C$ are positive constants which may change from line to line; they are absolute, unless a dependence is indicated. The number $K$ is fixed, and all statements are for $n$ large, depending on $K$. We say that an event has probability $1-o(1)$ if this holds uniformly over all groups of order $n$ and all data considered. We often use Chernoff's inequality: if $X$ is a sum of independent indicators with mean $\mu$, then $\PP(|X-\mu|\ge\delta\mu)\le2\exp(-\delta^2\mu/3)$ for $0<\delta\le1$, and Hoeffding's inequality $\PP(|X-\mu|\ge\lambda)\le2\exp(-2\lambda^2/N)$ if there are $N$ indicators.

\subsection{The sum of all labels}

\begin{lemma}\label{lem:sigma}
If $\sigma\ne0$, then $\sigma$ is the only element of order $2$ of $H$, $b$ is odd and $n$ is even. Moreover $\sigma=0$ if and only if the Sylow $2$-subgroups of $G$ are trivial or not cyclic.
\end{lemma}
\begin{proof}
Grouping each element of $H$ with its opposite, $\sum_{h\in H}h$ is the sum of the elements of $\{h:2h=0\}$. This is an elementary abelian $2$-group; the sum of its elements is $0$ if its order is $1$ or at least $4$, and it is the unique element $\tau$ of order $2$ if its order is $2$. As $\sigma=b\sum_{h\in H}h$, we have $\sigma\ne0$ if and only if $H$ has a unique element $\tau$ of order $2$ and $b$ is odd, and then $\sigma=\tau$. In this case the Sylow $2$-subgroup of $H$ is cyclic and not trivial, and it is isomorphic to those of $G$, because $b=|[G,G]|$ is odd. Conversely, if the Sylow $2$-subgroups of $G$ are cyclic and not trivial, then by Burnside's theorem $G$ has a normal subgroup of odd order whose quotient is isomorphic to them. It contains $[G,G]$, so $b$ is odd and the Sylow $2$-subgroup of $H$ is cyclic and not trivial; hence $H$ has a unique element of order $2$.
\end{proof}

\subsection{The upper bounds}

\begin{lemma}\label{lem:upper}
Let $E$ be a set of cells such that every name lies in at least $n-K$ cells of $E$, and let $0\le s\le2$. The number of families $(F_i)_{i\le n+s}$ of matchings which partition $E$ is at most $\exp(n^2(\log n-3+O_K(n^{-1/3})))$.
\end{lemma}
\begin{proof}
This is the argument of \cite{BDS}. Suppose that there is such a family, and choose one at random, uniformly. Give to the cells independent priorities, uniform on $[0,1]$, and reveal the indices $i(e)$ of the cells in the order of decreasing priorities. By the chain rule, the entropy of the family is the mean of the sum over $e$ of the entropy of $i(e)$ given what was revealed before. The latter is at most the mean of $\log N_e$, where $N_e$ is the number of indices $j$ such that no cell of $F_j$ which meets $e$ has been revealed. Fix the family, and let $u$ be the priority of $e$. If $F_j$ covers the three names of $e$ and $j\ne i(e)$, then three different cells of $F_j$ meet $e$, and the probability that none of them has been revealed is $u^3$. Each name is missed by at most $K+s$ of the $F_j$. So the mean of $N_e$, given the family and $u$, is at most $1+3(K+s)+(n+s)u^3$. By Jensen's inequality the logarithm of the number of families is at most
\[
 |E|\int_0^1\log\bigl(C_K+(n+s)u^3\bigr)\dif u=|E|\bigl(\log n-3+O_K(n^{-1/3})\bigr).
\]
For the last estimate write $\log(C_K+(n+s)u^3)=\log((n+s)u^3)+\log(1+C_K/((n+s)u^3))$ and substitute $u=n^{-1/3}w$ in the integral of the second term, which is integrable over $w\in(0,\infty)$. Finally $|E|=n^2+O(Kn)$.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:count} and~\ref{thm:chi} and of Corollary~\ref{cor:prescribed}}\label{ss:deduction}
\begin{proof}[Proof of Theorem~\ref{thm:count}]
Take $E=\Edges$ and $U_i=\varnothing$ in Theorem~\ref{thm:completion}. The balance condition is $\sigma=0$. The theorem counts families indexed by $I$, so it gives $n!\dec(G)$, and $\log n!=O(n\log n)$. This proves the assertion for $n\ge n_0(0)$. For the finitely many smaller groups with $\sigma=0$ it suffices to know that $\dec(G)\ge1$; this follows from the theorem of Hall--Paige type \cite[Section~1]{EMM} quoted above, by translating one transversal.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:prescribed}]
Let $E$ be the set of the cells outside $\bigcup_iF_i^0$, and let $U_i$ be the set of the names covered by $F_i^0$. The conditions \eqref{eq:gaps} hold, and $U_i$ has the signed sum $0=\sigma$ since it is a union of disjoint cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chi}]
Each partial transversal has at most $n$ cells, so $\chi(G)\ge n$, and if $\sigma=0$ there is equality by Theorem~\ref{thm:count}. Let $\sigma\ne0$. Then there is no transversal, each partial transversal has at most $n-1$ cells, and $(n+1)(n-1)<n^2$. So $\chi(G)\ge n+2$.

By Lemma~\ref{lem:sigma}, $2\sigma=0$ and $n$ is even. As all labels occur equally often on $C$, there is an involution $z\mapsto z'$ without fixed points on $C$ such that $\pi(z')=\pi(z)+\sigma$. Write $C$ as a disjoint union $C_1\cup C_2$ such that each pair $\{z,z'\}$ has one element in each part; so $|C_1|=|C_2|=n/2$. For $l=1,2$ there is a partial transversal $Q_l$ with set of colours $C_l$: choose a cell for one colour after the other; after $j<n/2$ choices, the rows and the columns already used exclude at most $2j<n$ of the cells of the next colour. The sets $Q_1$ and $Q_2$ are disjoint and have $n$ cells together. Let $E=\Edges\setminus(Q_1\cup Q_2)$, and index the cells of $Q_1\cup Q_2$ by $I$. For the cell $\{x,y,z\}$ with index $i$ let
\[
 U_i=\{x,y,z'\}.
\]
Then \eqref{eq:gaps} holds with $K=2$: a vertex belongs to $U_i$ if and only if it belongs to the cell of index $i$, and each colour belongs to exactly one cell of $Q_1\cup Q_2$ and to exactly one set $U_i$. By \eqref{eq:label}, $\pi(x)+\pi(y)-\pi(z')=-\sigma=\sigma$. So Theorem~\ref{thm:completion} gives $\exp(n^2(\log n-3+O(n^{-c})))$ partitions of $E$ into $n$ partial transversals with $n-1$ cells. Together with $Q_1$ and $Q_2$ we obtain partitions of $\Edges$ into $n+2$ partial transversals. The corresponding upper bound is Lemma~\ref{lem:upper} with $K=0$, $s=2$; forgetting the order of the parts changes the logarithm by $O(n\log n)$ only.
\end{proof}

In Theorem~\ref{thm:completion} the condition \eqref{eq:balance} is necessary: summing $\sgn(v)\pi(v)$ over the names covered by $F_i$ gives $0$, and summing over all names gives $\sigma+\sigma-\sigma=\sigma$. The upper bound for the number of families is Lemma~\ref{lem:upper} with $s=0$. So it remains to prove the lower bound under the condition \eqref{eq:balance}.

\subsection{Setting for the proof of the lower bound}\label{ss:setting}
From now on $E$ and $(U_i)$ are fixed, with \eqref{eq:gaps} and \eqref{eq:balance}. Let $V_i=(A\cup B\cup C)\setminus U_i$. We say that the pair $(i,v)$ is \emph{admissible} if $v\in V_i$, and that an \emph{assignment} $(i,e)$ is admissible if $e\in E$ and the three names of $e$ are in $V_i$. By \eqref{eq:gaps}
\begin{equation}\label{eq:margins}
 |V_i\cap A|=|V_i\cap B|=|V_i\cap C|\quad(i\in I),\qquad|\{i:v\in V_i\}|=d_E(v)\quad(\text{all names }v).
\end{equation}
For each index only $3K$ names are not admissible, for each name at most $K$ indices, and at most $K$ cells of $\Edges\setminus E$ contain it. These exceptions are negligible everywhere below, because we always have at least $n^{1-c}$ choices; at first reading one may assume that $K=0$. The parameters are
\begin{equation}\label{eq:parameters}
 a=10^{-7},\quad t=n^{-a},\quad p=t^4,\quad r=t+p,\quad\beta=t^{20},\quad q=n^{-a/13},\quad\theta=C_0\sqrt q,
\end{equation}
where $C_0$ is a large absolute constant, which is chosen in Section~\ref{sec:proof} and depends only on the constant in Proposition~\ref{prop:install}(b). So $\beta<p<t<q<\theta$, up to constants, and all these numbers are at least $n^{-10^{-5}}$.

The proof has the following steps.
\begin{enumerate}
\item We choose random sets: a set $E_0$ of cells, and for each index $i$ a set $C_i$ of colours and two disjoint sets $R_i,T_i$ of vertices. We show that, whatever happens later, the cells which remain at the end can be assigned so that every class has the right colours, provided that we may leave some vertices of $R_i$ uncovered in the class $i$ (Section~\ref{sec:closing}).
\item We put into each class $i$ a small rainbow set $P_i$ of cells, which covers the vertices of $T_i$ twice and avoids $R_i$. The $P_i$ can be modified so as to repair all defects which may occur in the first step (Sections~\ref{sec:corrections} to~\ref{sec:installation}).
\item We assign almost all other cells by a random greedy procedure, which has at least $\exp(n^2(\log n-3-O(n^{-c})))$ outcomes (Section~\ref{sec:counting}).
\item For each outcome, we assign the remaining cells by the first step. The classes now have the right colours; each vertex of $T_i$ is covered twice, and some vertices of $R_i$ are not covered. We modify the sets $P_i$ to repair this (Section~\ref{sec:proof}).
\end{enumerate}

\section{Assigning the last cells}\label{sec:closing}

\subsection{Statement}
Make the following random choices, all independent.
\begin{itemize}
\item Each cell of $E$ belongs to $E_0$ with probability $p$.
\item For each admissible pair $(i,z)$ with $z\in C$, the colour $z$ belongs to $C_i$ with probability $p$.
\item For each admissible pair $(i,v)$ with $v\in A\cup B$, the vertex $v$ belongs to $R_i$ with probability $r$, to $T_i$ with probability $t$, and to none of them otherwise. So $R_i\cap T_i=\varnothing$.
\end{itemize}

\begin{theorem}\label{thm:closing}
With probability $1-o(1)$ the following holds for \emph{all} sets $\widehat E$, $\widehat V_i$, $\widehat C_i$ $(i\in I)$ such that
\[
 E_0\subset\widehat E\subset E,\qquad R_i\subset\widehat V_i\subset V_i\cap(A\cup B),\qquad C_i\subset\widehat C_i\subset V_i\cap C ,
\]
\begin{equation}\label{eq:excess}
 \begin{aligned}
 |\widehat V_i\setminus R_i|,\ |\widehat C_i\setminus C_i|&\le\beta n&&(i\in I),\\
 |\{i:v\in\widehat V_i\setminus R_i\}|,\ |\{i:z\in\widehat C_i\setminus C_i\}|&\le\beta n&&(v\in A\cup B,\ z\in C),
 \end{aligned}
\end{equation}
\begin{equation}\label{eq:exact}
 d_{\widehat E}(v)=\sum_{i\in I}\bigl(\ind_{\{v\in\widehat V_i\}}-\ind_{\{v\in T_i\}}\bigr)\quad(v\in A\cup B),\qquad d_{\widehat E}(z)=\sum_{i\in I}\ind_{\{z\in\widehat C_i\}}\quad(z\in C).
\end{equation}
There is a partition of $\widehat E$ into matchings $F_i$ $(i\in I)$ with
\[
 C(F_i)=\widehat C_i\qquad\text{and}\qquad\widehat V_i\setminus R_i\subset V(F_i)\subset\widehat V_i .
\]
\end{theorem}

In words: the cells of $\widehat E$ can be assigned as soon as their numbers are right. Each class $i$ receives each colour of $\widehat C_i$ once; the vertices outside $R_i$ which are still free are all covered; and the vertices of $R_i$ are covered at most once. In the application the sets $\widehat E$, $\widehat V_i$, $\widehat C_i$ are what the greedy procedure leaves over, so it is essential that the random sets are good for all of them simultaneously.

\subsection{Properties of the random sets}
Split the random sets further, at random and independently: each cell of $E_0$ is put into one of four sets $E_A,E_B,E_C,E_*$ with probability $\frac14$ each, each element of $C_i$ into one of $C_i^1,C_i^2,C_i^*$ with probability $\frac13$ each, and each element of $R_i$ into one of $R_i^1,R_i^2,R_i^3,R_i^*$ with probability $\frac14$ each. Let
\[
 \Delta=p^2rn,\qquad s=(r/4)^2,\qquad s_0=\lceil(\log n)^2/s\rceil ,
\]
and for a colour $z$ let $E^z$ be the set of the cells of $E$ which contain $z$, and $I^z=\{i:z\in V_i\}$. The cells of $E^z$ have no common vertices. We say that a pair $(i,e)$ is \emph{good} if both vertices of $e$ belong to $R_i^*$.

\begin{lemma}\label{lem:typical}
With probability $1-o(1)$ the following statements hold for all $i\in I$, all vertices $v$, all colours $z$ and all cells $e\in E$.
\begin{enumerate}
\item[(a)] $d_{E_0}(v)$, $d_{E_0}(z)$, $|\{i:z\in C_i\}|$ and $\sum_i(\ind_{\{v\in R_i\}}-\ind_{\{v\in T_i\}})$ are $pn+o(\beta n)$.
\item[(b)] At most $\Delta$ cells $\{v,w,z'\}\in E_0$ containing $v$ satisfy $w\in R_i^*$ and $z'\in C_i$.
\item[(c)] At least $pr^2n/100$ indices $i$ are such that $R_i^1$ contains the two vertices of $e$ and $C_i^1$ contains its colour.
\item[(d)] If $v$ is on the side $X\in\{A,B\}$, at least $p^2rn/100$ cells $\{v,w,z'\}\in E_X$ satisfy $w\in R_i^2$ and $z'\in C_i^2$.
\item[(e)] At least $pr^2n/200$ cells of $E_C$ which contain $z$ have both vertices in $R_i^3$.
\item[(f)] Let $I_*^z=\{i:z\in C_i^*\}$ and $E_*^z=E^z\cap E_*$. Then $|I_*^z|,|E_*^z|\ge pn/5$. If $i\in I^z$, at least $spn/10$ cells $e'\in E_*^z$ form a good pair with $i$. If $e\in E^z$, at least $spn/10$ indices $i'\in I_*^z$ form a good pair with $e$.
\item[(g)] For all $J\subset I^z$ and $Q\subset E^z$ with $|J|,|Q|\ge s_0$, there are at least $\frac12s|J||Q|$ good pairs in $J\times Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each statement concerns sums of independent indicators, because the names of one kind in the cells containing a given name are all different, and the cells of one colour have disjoint sets of vertices. The pairs and cells which are not admissible change the numbers of trials by $O(K)$ only. In (a) the means are $pn+O(K)$, since $r-t=p$; by Hoeffding's inequality, applied to the sums over $R_i$ and over $T_i$ separately, the deviations are at most $n^{2/3}=o(\beta n)$. The means in (b), (c), (d), (e) and those of $|I_*^z|$ and $|E_*^z|$ are, up to a factor $1+O(K/n)$,
\[
 \frac{p^2rn}4,\qquad \frac{pr^2n}{48},\qquad\frac{p^2rn}{48},\qquad\frac{pr^2n}{64},\qquad\frac{pn}3,\qquad\frac{pn}4 .
\]
All of them are powers of $n$, and Chernoff's inequality is sufficient for a union over all choices. For the rest of (f), condition on $I_*^z$ and $E_*^z$, which are independent of the sets $R_i$ and of their splitting. Given $z$, the events that $(i,e)$ is good, for the admissible assignments $(i,e)$ with $e\in E^z$, are independent and have probability $s$.

(g) Let $|J|=j$ and $|Q|=k$. At most $2K$ pairs $(i,e)\in J\times Q$ are not admissible for a given $i$, and also for a given $e$; so at least $\frac34jk$ pairs are admissible. By Chernoff's inequality the statement fails for $J$ and $Q$ with probability at most $2\exp(-csjk)$. There are at most $n^{j+k}$ choices of $(J,Q)$ for given $j,k$, and $sjk\ge(\log n)^2\max(j,k)$. So a union bound is possible.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:closing}}
Suppose that the sets $E_0,C_i,R_i,T_i$ can be split such that the statements of Lemma~\ref{lem:typical} hold; this has probability $1-o(1)$. Fix such a splitting, and let $\widehat E$, $\widehat V_i$, $\widehat C_i$ be given as in the theorem. The random choices are now fixed. By (a), \eqref{eq:excess} and \eqref{eq:exact},
\begin{equation}\label{eq:extra}
 d_{\widehat E\setminus E_0}(v)\le2\beta n\qquad\text{for all names }v .
\end{equation}

\emph{First part: the exceptions.} We assign some cells to indices, in three steps. All the thresholds in (c), (d) and (e) are much larger than $\beta n$.
\begin{enumerate}
\item Assign each cell $e\in\widehat E\setminus E_0$ to an index $i$ as in (c). We require that no cell which meets $e$ has been assigned to $i$ before in this step; by \eqref{eq:extra} this excludes at most $6\beta n$ indices.
\item For each $i$ and each $v\in\widehat V_i\setminus R_i$, assign to $i$ a cell $\{v,w,z\}$ as in (d). It must not have been used before in this step. A cell of $E_X$ is used only for its vertex on the side $X$, so by \eqref{eq:excess} at most $\beta n$ cells are excluded in this way. We also require that $w$ and $z$ have not been used in the class $i$ in this step; this excludes at most $2\beta n$ cells.
\item For each $i$ and each $z\in\widehat C_i\setminus C_i$, assign to $i$ a cell containing $z$ as in (e), which has not been used before and whose vertices have not been used in the class $i$ in this step; this excludes at most $3\beta n$ cells.
\end{enumerate}
The three steps use cells of the disjoint sets $E\setminus E_0$, $E_A\cup E_B$ and $E_C$. In the class $i$ they use vertices of the disjoint sets $R_i^1$, $(\widehat V_i\setminus R_i)\cup R_i^2$ and $R_i^3$, and colours of the disjoint sets $C_i^1$, $C_i^2$ and $\widehat C_i\setminus C_i$. So the cells assigned to $i$ form a matching $F_i^0$.

For a colour $z$ let $Q^z$ be the set of the cells of $\widehat E$ which contain $z$ and have not been assigned, and let $J^z$ be the set of the indices $i$ such that $z\in\widehat C_i\setminus C(F_i^0)$. All cells of $\widehat E\setminus E_0$ and all colours of $\widehat C_i\setminus C_i$ have been used, while $E_*$ and $C_i^*$ are untouched. Hence
\begin{equation}\label{eq:rest}
 E_*^z\subset Q^z\subset E_0,\qquad I_*^z\subset J^z\subset\{i:z\in C_i\},\qquad|Q^z|=|J^z|=:m_z\ge\frac{pn}5 .
\end{equation}
The equality of the sizes follows from \eqref{eq:exact}, because every cell of colour $z$ in some $F_i^0$ removes one element from each side.

\emph{Second part: a condition of Hall which tolerates conflicts.} It remains to find for each colour $z$ a bijection between $Q^z$ and $J^z$ such that all pairs $(i,e)$ which are used are good, and such that two cells assigned to the same index, which have different colours, have no common vertex. The new vertices are in $R_i^*$, so there is no conflict with $F_i^0$.

Let $\mathcal G$ be the set of all good pairs $(i,e)$ with $e\in Q^z$ and $i\in J^z$, for all colours $z$. We select some of them at random. Give to each pair of $\mathcal G$ independently a bit, which is $1$ with probability $\omega=1/(16\Delta)$. We say that $(i,e)\in\mathcal G$ has a \emph{conflict} at a vertex $v$ of $e$ if some other pair $(i,e')\in\mathcal G$ with $v\in e'$ has the bit $1$. By (b) and \eqref{eq:rest} there are at most $\Delta$ such pairs $(i,e')$, so this has probability at most $\frac1{16}$. The pair $(i,e)$ \emph{survives} if its bit is $1$ and it has no conflict. If $(i,e)$ and $(i,e')$ both survive, then $e$ and $e'$ have no common vertex. Hence it suffices to show that with positive probability, for every $z$ the bipartite graph on $J^z\cup Q^z$ formed by the surviving pairs has a perfect matching.

Fix $z$, and let $J\subset J^z$ and $Q\subset Q^z$ with $|J|+|Q|=m_z+1$ and $k=\min(|J|,|Q|)$. Let $\mathcal G'$ be the set of the good pairs in $J\times Q$. We claim that $|\mathcal G'|\ge kspn/20$. If $k<s_0$, then by (f) and \eqref{eq:rest} each element of the smaller set belongs to at least $spn/10$ good pairs in $J^z\times Q^z$, and at most $k-1$ of them are outside $J\times Q$; note that $s_0=o(spn)$. If $k\ge s_0$, the claim follows from (g), since the larger set has more than $pn/10$ elements.

We bound the probability that no pair of $\mathcal G'$ survives. The cells of $Q$ have the same colour, so they have no common vertices. Hence the conflicts of the pairs of $\mathcal G'$ depend only on the bits of pairs $(i,e')$ for which $e'$ has another colour, and not on the bits of $\mathcal G'$; and for $X\in\{A,B\}$ the events that $(i,e)$ has a conflict at the vertex of $e$ in $X$, for $(i,e)\in\mathcal G'$, depend on disjoint sets of bits, so they are independent. Let $S$ be the set of the pairs of $\mathcal G'$ with bit $1$. If none of them survives, then all have a conflict, and there are $X\in\{A,B\}$ and a subset of $S$ with at least $\frac12|S|$ elements which all have a conflict on the side $X$. Given $S$, this has probability at most $2\cdot2^{|S|}\cdot16^{-|S|/2}=2\cdot2^{-|S|}$. Taking the mean over $S$, we see that no pair of $\mathcal G'$ survives with probability at most
\[
 2\Bigl(1-\frac\omega2\Bigr)^{|\mathcal G'|}\le2\exp\Bigl(-\frac{kspn}{640\Delta}\Bigr)=2\exp\Bigl(-\frac{kr}{10240p}\Bigr).
\]
For given $z$ and $k$ there are at most $2n^{2k-1}$ choices of $(J,Q)$, because one of the two sets has $k$ elements and the complement of the other one has $k-1$. As $r/p\ge t^{-3}=n^{3a}$ is much larger than $\log n$, the union over $z$, $k$, $J$ and $Q$ has a small probability. So there is a choice of the bits such that in all cases at least one pair of $J\times Q$ survives. Then Hall's condition holds for each $z$: if some $j$ elements of one side had together at most $j-1$ neighbours, there would be a set of $m_z-j+1$ elements of the other side without surviving pairs.

Let $F_i$ be the union of $F_i^0$ and of the cells assigned to $i$ by these perfect matchings. It has all the required properties.\qed

\section{Assigning almost all cells, and counting}\label{sec:counting}

We regard an assignment $(i,\{x,y,z\})$ as an edge with four elements,
\[
 \{e,(i,x),(i,y),(i,z)\},\qquad e=\{x,y,z\}.
\]
Let $\hyp_0$ be the hypergraph with these $n^3$ edges, for $i\in I$ and $e\in\Edges$. Its $4n^2$ vertices are called \emph{resources}: the $n^2$ cells and the $3n^2$ pairs $(i,v)$. Every resource has degree $n$, and two resources have at most one common edge. A matching of $\hyp_0$ is a way to assign some cells to indices such that each class is a partial transversal.

\subsection{Weights with prescribed margins}
For weights $w=(w_{i,e})$ on the edges of $\hyp_0$ let $\marg w$ be the function on the resources whose value is the sum of the weights of the edges containing the resource. We need weights which are nearly constant, have nearly constant margins, and vanish on the edges containing a resource which is no longer available.

\begin{lemma}\label{lem:weights}
There is an absolute constant $C$ such that the following holds. Let $0<\xi\le\vartheta\le\frac1{50}$. Let $\hyp$ be obtained from $\hyp_0$ by deleting some resources and all edges containing them, and suppose that every remaining resource has degree at least $(1-\vartheta)n$ in $\hyp$. Let $h$ be the function on the resources which is $0$ on the deleted ones and $1$ on the others, and suppose that for all $i$ and $v$
\begin{equation}\label{eq:defects}
 \Bigl|\sum_{i'\in I}h_{i',v}-\sum_{e\ni v}h_e\Bigr|\le\xi n,\qquad\Bigl|\sum_{x\in X}h_{i,x}-\sum_{x\in X'}h_{i,x}\Bigr|\le\xi n\quad(X,X'\in\{A,B,C\}).
\end{equation}
Then there are weights $w$ on the edges of $\hyp$ with $|nw_{i,e}-1|\le C\vartheta$ and $|\marg w-h|\le11\xi$ everywhere.
\end{lemma}
\begin{proof}
For a function $h$ on the resources put $\bar h_v=\sum_{e\ni v}h_e$, $\bar h=\sum_eh_e$, $h_i=\sum_{x\in A}h_{i,x}$, and
\[
 (Lh)_{i,e}=\frac{h_e}n+\frac1n\sum_{v\in e}\Bigl(h_{i,v}-\frac{\bar h_v}n\Bigr)-\frac2{n^2}\Bigl(h_i-\frac{\bar h}n\Bigr).
\]
Let $\norm\cdot$ be the maximum norm. Clearly $\norm{Lh}\le11\norm h/n$. If the numbers in \eqref{eq:defects} are at most $\delta n$, then $\norm{\marg Lh-h}\le5\delta$. Indeed, at a cell $e$
\[
 (\marg Lh-h)_e=\frac1n\sum_{v\in e}\Bigl(\sum_ih_{i,v}-\bar h_v\Bigr)-\frac2{n^2}\Bigl(\sum_ih_i-\bar h\Bigr),
\]
and $\sum_ih_i-\bar h=\sum_{x\in A}(\sum_ih_{i,x}-\bar h_x)$. At a pair $(i,v)$ with $v\in X$, each name of the two other kinds lies in exactly one cell with $v$, so the terms $h_{i,v'}$ add up to the sums $\sum_{x\in X'}h_{i,x}$ for $X'\ne X$, and the $\bar h_{v'}$ to $\bar h$ for both kinds. This gives
\[
 (\marg Lh-h)_{i,v}=\frac1n\sum_{X'\ne X}\Bigl(\sum_{x\in X'}h_{i,x}-h_i\Bigr).
\]
In particular $\marg Lh=h$ if there are no defects, for instance if $h=\marg w'$ for some weights $w'$; so $\marg L\marg=\marg$.

Now let $h$ be the function in the lemma. Start with $w=1/n$ on the edges of $\hyp$ and $w=0$ on the others, and replace repeatedly $w$ by $w+\Pi L\rho$, where $\rho=h-\marg w$ and $\Pi$ is the restriction to the edges of $\hyp$. The new residual vanishes on the deleted resources. On the other ones it is
\[
 \rho-\marg\Pi L\rho=(\rho-\marg L\rho)+\marg(1-\Pi)L\rho=(h-\marg Lh)+\marg(1-\Pi)L\rho ,
\]
which is at most $5\xi+\vartheta n\cdot11\norm\rho/n$ in absolute value. As long as $\norm\rho>11\xi$ this is less than $(\frac5{11}+\frac{11}{50})\norm\rho<\frac34\norm\rho$. So after finitely many steps $\norm\rho\le11\xi$. The first residual has norm at most $\vartheta$, so the changes of the weights add up to at most $\frac{11}n\cdot4\vartheta$.
\end{proof}

\subsection{The random greedy procedure}
\begin{proposition}\label{prop:greedy}
Let $\hyp$ be a $4$-uniform hypergraph in which two vertices have at most one common edge, with $4n^2(1-O(\theta))\le|V(\hyp)|\le4n^2$. Let $w$ be positive weights on its edges, at most $(1+O(\theta))/n$, such that for every vertex $u$ the sum of the weights of the edges containing $u$ differs from $1$ by at most $n^{-1/4}$. Let $(S,m)$ be at most $n^3$ pairs of a set $S\subset V(\hyp)$ and a number $m$ with $|S|\le m$ and $n^{0.7}\le m\le4n^2$. Then there are at least
\[
 \exp\bigl(n^2(\log n-3-O(\theta\log n))\bigr)
\]
matchings of $\hyp$ which have $n^2(1-O(\theta))$ edges and leave at most $\beta m/2$ vertices of each $S$ uncovered.
\end{proposition}
\begin{proof}
We add the pair $(V(\hyp),4n^2)$ to the pairs $(S,m)$. Let
\[
 \tau=\frac1{(1+\beta)n^2},\qquad p_j=1-j\tau,\qquad p_*=\frac\beta4,\qquad N=\Bigl\lfloor\frac{1-p_*}\tau\Bigr\rfloor .
\]
Let $V_0=V(\hyp)$. For $j=0,1,\dots,N-1$, given the set $V_j$ of the vertices which are still present, select at most one edge $f\subset V_j$, each with probability $\tau w_f/p_j^4$, and remove its four vertices. The selected edges form a matching. The idea is that a vertex is still present at the time $j$ with probability about $p_j$. For every vertex $u$, present or not, and for every pair $(S,m)$ let
\[
 D_u(j)=\sum_{f\ni u,\ f\setminus\{u\}\subset V_j}w_f,\qquad X_S(j)=\frac{|S\cap V_j|}m,
\]
and let $Z_j$ be the maximum of $|D_u(j)/p_j^3-1|$ and of $|X_S(j)/p_j-|S|/m|$ over all $u$ and $(S,m)$. So $Z_0\le n^{-1/4}$. We stop the procedure at the first time $j$ such that $Z_j>\beta/20$. Before this time we have $|V_j|\le4n^2p_j(1+Z_j)$, so the sum of the probabilities of the edges is at most
\[
 \frac\tau4\sum_{u\in V_j}\frac{D_u(j)}{p_j^4}\le\frac\tau4|V_j|\frac{1+Z_j}{p_j}\le\frac{(1+Z_j)^2}{1+\beta}<1 ,
\]
and the procedure is well defined. A vertex $u\in V_j$ is removed in the step $j$ with probability
\begin{equation}\label{eq:remove}
 \frac{\tau D_u(j)}{p_j^4}=\frac\tau{p_j}(1+\epsilon),\qquad|\epsilon|\le Z_j,
\end{equation}
and two given vertices are removed together with probability at most $2\tau/(np_j^4)$.

\emph{Concentration.} Let $\E_j$ be the expectation given the steps before $j$. An edge counted by $D_u(j)$ is lost if one of its three vertices different from $u$ is removed. So by \eqref{eq:remove} $\E_jD_u(j+1)=D_u(j)(1-3\frac\tau{p_j}(1+\epsilon))$ with $|\epsilon|\le Z_j+2/(np_j^3)$, and in the same way $\E_jX_S(j+1)=X_S(j)(1-\frac\tau{p_j}(1+\epsilon))$ with $|\epsilon|\le Z_j$. Let $Y_j$ be one of the normalised quantities $D_u(j)/p_j^3$ and $X_S(j)/p_j$; they are at most $2$ before the stopping time. Since $p_{j+1}=p_j(1-\tau/p_j)$,
\[
 |\E_jY_{j+1}-Y_j|\le100\,\frac\tau{p_j}\Bigl(Z_j+\frac1{np_*^3}+\frac\tau{p_*}\Bigr).
\]
Consider the martingale formed by the centred increments of $Y_j$, stopped at the stopping time. At most four vertices are removed in a step, and each of them has at most one common edge with $u$. So $D_u$ changes by at most $8/n$ in a step, and the expected change is at most $8\tau p_j^2$. Hence for $Y_j=D_u(j)/p_j^3$ the sum of the conditional variances is at most $C/(np_*^4)$, and the increments are at most $C/(np_*^3)$. For $Y_j=X_S(j)/p_j$ the corresponding bounds are $C/(mp_*^2)$ and $C/(mp_*)$, because $X_S$ changes by at most $4/m$ and by at most $4\tau$ in expectation. For a martingale with increments at most $B$ and sum of conditional variances at most $W$ one has
\begin{equation}\label{eq:freedman}
 \PP(|\text{martingale}|\ge\lambda)\le2\exp\bigl(-c\min(\lambda^2/W,\lambda/B)\bigr).
\end{equation}
With $\lambda=n^{-1/5}$ the exponent is at least a positive power of $n$ in all cases, since $m\ge n^{0.7}$ and $p_*\ge n^{-10^{-4}}$. So with probability $1-o(1)$ all these martingales are at most $n^{-1/5}$ in absolute value at all times. Since $\sum_{k<j}\tau/p_k\le\log(1/p_j)\le\log(1/p_*)$, we then have up to and including the stopping time
\[
 Z_j\le3n^{-1/5}+100\sum_{k<j}\frac\tau{p_k}Z_k,\qquad\text{hence}\qquad Z_j\le3n^{-1/5}\exp\Bigl(100\log\frac1{p_*}\Bigr)=3n^{-1/5}p_*^{-100}=o(\beta).
\]
Therefore the procedure is not stopped before the step $N$. At the end, the uncovered vertices of $S$ are those which are still present; their number is at most $p_Nm(1+Z_N)\le\beta m/2$, since $p_N\le p_*+\tau$. For $S=V(\hyp)$ this shows that $n^2(1-O(\theta))$ edges are selected.

\emph{Counting.} Let $M$ be a matching with $l=n^2(1-O(\theta))$ edges. If the procedure selects exactly the edges of $M$, there is an injection from $M$ to the set of the steps; for a given injection, the probability that each edge is selected at the prescribed time is at most the product of the conditional probabilities $\tau w_f/p_j^4$. So the probability that $M$ is the result is at most
\[
 \Bigl(\frac{(1+O(\theta))\tau}n\Bigr)^lN!\prod_{j<N}p_j^{-4}.
\]
Here $l\log(n/\tau)=3n^2\log n+O(\theta n^2\log n)$. As $N\le1/\tau=(1+\beta)n^2$, we have $\log N!\le2n^2\log n-n^2+O(\theta n^2\log n)$. Finally $\sum_{j<N}\log(1/p_j)\le\frac1\tau\int_0^1\log\frac1{1-x}\dif x=\frac1\tau$, which gives $4n^2+O(\theta n^2)$ for the last factor. Altogether the probability is at most
\[
 \exp\bigl(-n^2\log n+3n^2+O(\theta n^2\log n)\bigr).
\]
The matchings with the required properties have together a probability of at least $\frac12$, so their number is at least as stated.
\end{proof}

The inequality \eqref{eq:freedman} follows by the usual method: for $|\lambda'|\le1/B$ the conditional exponential moment of an increment $\zeta$ is at most $\exp(C\lambda'^2\E_j\zeta^2)$; multiply over the steps, and choose $\lambda'=c\min(\lambda/W,1/B)$.

\section{Lists of rectangles}\label{sec:corrections}

This section is purely combinatorial; there is no group. We show that a sparse list of small operations, fixed in advance, is sufficient to correct all tables of defects with a given sparse support.

\subsection{Terminology}
Let $J$ and $X$ be finite sets, the sets of \emph{rows} and \emph{columns}. A \emph{place} is an element $(i,x)$ of $J\times X$. An \emph{operation} is a matrix in $\Z^{J\times X}$ with entries in $\{-1,0,1\}$. It \emph{uses} the places where its entry is not $0$, \emph{positively} or \emph{negatively} according to the sign. For $i\ne j$ in $J$ and $x\ne y$ in $X$ the \emph{rectangle}
\[
 \rect{(i,x)}{(j,y)}
\]
is the operation $(\bv_i-\bv_j)(\bv_x-\bv_y)^\T$. It uses $(i,x)$ and $(j,y)$ positively, and $(i,y)$ and $(j,x)$ negatively. A \emph{list} is a finite family of operations. A sublist is called \emph{clean} if no place is used twice positively, and no place is used twice negatively. A list \emph{generates} a matrix $D$ if $D$ is the sum of one of its clean sublists. Then $D$ has entries in $\{-1,0,1\}$, and in this sublist a place where $D$ vanishes is either not used, or used once with each sign.

A matrix with integer entries has \emph{zero margins} if all its row sums and column sums are $0$. The sum of rectangles has zero margins.

It will be convenient to add new rows and new columns, which we call \emph{formal}. A list on $J\times X$ with additional formal rows and columns generates $D\in\Z^{J\times X}$ if it generates the matrix $D$ extended by $0$.

\subsection{Dense tables}

\begin{lemma}\label{lem:halving}
Let $J$ be a set with $m\ge1$ elements. There is a directed graph whose vertices are the elements of $J$ and $O(m\log(2m))$ others, called \emph{formal}, with in- and outdegrees at most $3$, such that for every $f\in\{-1,0,1\}^J$ with sum $0$ there is a set of arcs with the following property: each vertex is the start of at most one of them and the end of at most one of them, and
\[
 \sum_{u\to v}(\bv_u-\bv_v)=f ,
\]
where the sum is over these arcs, and $f$ is extended by $0$ to the formal vertices. No arc of this set contains a vertex $i\in J$ with $f_i=0$, none of them ends in $i$ if $f_i=1$, and none starts in $i$ if $f_i=-1$.
\end{lemma}
\begin{proof}
Let $2^k\ge m$ be the smallest possible power of $2$. The formal vertices are divided into the \emph{levels} $0,\dots,k$, with $2^k$ vertices each; so each vertex of the level $l$ has a copy on the level $l+1$, and we also attach to each $i\in J$ a copy on the level $0$. Divide the level $l$ into $2^l$ blocks of $2^{k-l}$ vertices, such that each block corresponds to two blocks of the level $l+1$, its \emph{halves}; for $l<k$ pair the vertices $v$ of the first half with the vertices $v'$ of the second. The graph has the arcs in both directions between each vertex and its copy, and between $v$ and $v'$ for each pair.

Let $f$ be given. If $f_i=1$ take the arc from $i$ to its copy, if $f_i=-1$ the arc from the copy to $i$. This gives $f$ on $J$ and $-f^0$ on the level $0$, where $f^0$ is a copy of $f$ completed by zeros. Suppose that on a level $l<k$ it remains to generate $f^l$, with values in $\{-1,0,1\}$ and sum $0$ in each block. In a block, the numbers $\mu_v=\frac12(f^l_v+f^l_{v'})$, for $v$ in the first half, have the sum $0$. So an even number of them are not integers. Round one half of these up and the other half down. This gives integers $g_v$ with sum $0$, and with $g_{v'}=f^l_v+f^l_{v'}-g_v$ also the second half has the sum $0$. All $g_v,g_{v'}$ and all differences $f^l_v-g_v=g_{v'}-f^l_{v'}$ are in $\{-1,0,1\}$. Take the arc from $v$ to $v'$ if this difference is $1$, and the arc from $v'$ to $v$ if it is $-1$; this gives $f^l-g$. Then take arcs between the level $l$ and the level $l+1$ as above, to generate $g$ on the level $l$ and $-f^{l+1}$ on the next one, where $f^{l+1}$ is a copy of $g$. On the level $k$ the blocks have one element, so $f^k=0$.

The successive contributions at a vertex of the level $l$ are $-f^l$, $f^l-g$ and $g$. They are in $\{-1,0,1\}$ and have the sum $0$. So at most one of them is $1$ and at most one is $-1$, that is, at most one arc starts there and at most one ends there.
\end{proof}

Let $x\ne y$ be two columns and let $J$ be a set of $m$ rows. Take a new formal row for each formal vertex of the lemma, and for each arc $u\to v$ the rectangle $\rect{(u,x)}{(v,y)}$. We call this list a \emph{transfer} from $x$ to $y$ on $J$. For every $f\in\{-1,0,1\}^J$ with sum $0$ it generates $f(\bv_x-\bv_y)^\T$, by the sublist which corresponds to the arcs of the lemma. The rows with $f_i=0$ are not used. If a row $i$ is never needed with $f_i=1$, we may omit the arc which starts in $i$, and similarly for $f_i=-1$ and the arc which ends in $i$.

\begin{lemma}\label{lem:dense}
Let $J$ and $X$ be sets with $m$ and $u$ elements. There is a list of $O(mu\log(2m)\log(2u))$ rectangles, on $J\times X$ with additional formal rows and columns, which generates every matrix $D\in\{-1,0,1\}^{J\times X}$ with zero margins, in such a way that the places of $J\times X$ where $D$ vanishes are not used. Each place is used by $O(1)$ rectangles of the list. Each row of $J$ is used $O(u\log(2u))$ times, each column $O(m\log(2m))$ times, and each formal row $O(1)$ times. If for each place of $J\times X$ a set of allowed signs is given, then the list can be chosen such that it uses these places with allowed signs only, and generates all $D$ which respect the signs.
\end{lemma}
\begin{proof}
We use the same idea for the columns. Let $2^k\ge u$ be the smallest possible power of $2$. For $l=0,\dots,k$ take $2^k$ new formal columns, the \emph{level} $l$. We use transfers on $J$, each with its own formal rows. The first ones go from each column $x\in X$ to a column of the level $0$, its copy. For $D$ as in the lemma, use them with $f=D_{\cdot x}$. This gives $D$ on $X$ and $-Z^0$ on the level $0$, where $Z^0$ is a copy of $D$ completed by zero columns.

It remains to generate $Z^0$ on the level $0$. Divide the levels into blocks and halves as before. Suppose that on the level $l<k$ we have to generate a matrix $Z^l$ with entries in $\{-1,0,1\}$, zero column sums, and zero row sums in each block. Let $y'$ be the column of the second half which is paired with the column $y$ of the first half. We claim that there is a matrix $W$ of the same kind, with zero row sums in each half, such that for each pair
\[
 W_{iy}+W_{iy'}=Z^l_{iy}+Z^l_{iy'},\qquad W_{iy},W_{iy'}\in\{\lfloor\mu\rfloor,\lceil\mu\rceil\},\quad\mu=\tfrac12(Z^l_{iy}+Z^l_{iy'}).
\]
Indeed the numbers $\mu$, for $y$ in the first halves, form a table with zero column sums and zero row sums in each half. Its entries can be rounded up or down without changing these sums: the entries which are not integers form a bipartite graph without vertices of degree one, so there is a cycle, along which we can add and subtract the same number alternately until one more entry is an integer. This defines $W$ on the first halves, and then on the second halves. The difference $f=Z^l_{\cdot y}-W_{\cdot y}=W_{\cdot y'}-Z^l_{\cdot y'}$ has entries in $\{-1,0,1\}$ and sum $0$. A transfer from $y$ to $y'$ gives $Z^l-W$ on these two columns. Then transfers from the columns of the level $l$ to their copies on the level $l+1$, with $f=W_{\cdot y}$, give $W$ on the level $l$ and $-Z^{l+1}$ on the level $l+1$, where $Z^{l+1}$ is a copy of $W$. On the level $k$ the blocks have one column, so $Z^k=0$.

The list of all these transfers does not depend on $D$. In a row $i\in J$ and a column of the level $l$ the successive contributions are $-Z^l$, $Z^l-W$ and $W$. They belong to $\{-1,0,1\}$ and have the sum $0$, so the sublist is clean. There are $O(u\log(2u))$ transfers, each column belongs to at most three of them, and each of them has $O(m\log(2m))$ rectangles and uses each row of $J$ at most $4$ times. The places of $J\times X$ are used only by the first transfers, with $f=D_{\cdot x}$, and by Lemma~\ref{lem:halving} those with $f_i=0$ are not used. The last assertion follows by omitting arcs as explained above.
\end{proof}

\subsection{Sparse tables, with formal rows and columns}
Now let $|I|=n$, let $X$ be a set with $n/(\log n)^2\le|X|\le n$, and let $0<\alpha<1$ be fixed. Let $\Gamma\subset I\times X$ be a set of places with at most $n^{1-\alpha}$ elements in each row and each column, and suppose that a sign is given to each of them. We say that a matrix $D\in\{-1,0,1\}^{I\times X}$ is \emph{carried} by $\Gamma$ if it vanishes outside $\Gamma$ and has zero margins, and its non-zero entries have the given signs. Let
\[
 L=n^{1-\alpha/3}(\log n)^2 .
\]

\begin{lemma}\label{lem:sparse}
For $n$ large there is a list of at most $C_\alpha n^{2-2\alpha/3}(\log n)^2$ rectangles, on $I\times X$ with additional formal rows and columns, which generates all matrices carried by $\Gamma$. It uses each place $O(1)$ times and each row and column at most $C_\alpha L$ times. The places of $I\times X$ which it uses belong to $\Gamma$, and are used with the given sign only.
\end{lemma}
\begin{proof}
Let $g=\lceil n^{\alpha/3}\rceil$. \emph{We first divide $I$ and $X$ into groups of at most $g$ elements, $\lceil n/g\rceil$ groups of rows and $\lceil|X|/g\rceil$ groups of columns, such that $|\Gamma\cap(J\times Y)|\le\kappa$ for each group $J$ of rows and each group $Y$ of columns, where $\kappa$ depends only on $\alpha$.} Let $l=\lceil12/\alpha\rceil$. For a random division of $X$, the probability that a given group contains $l$ of the at most $n^{1-\alpha}$ neighbours of a given row is at most $(n^{1-\alpha}g/|X|)^l\le n^{-7}$. So there is a division of $X$ such that this never happens. Then for each $Y$ at most $gn^{1-\alpha}$ rows have a neighbour in $Y$. For a random division of $I$, the probability that a given group contains $l$ of these rows is at most $(g\cdot gn^{1-\alpha}/n)^l\le n^{-3}$. So there is a division of $I$ such that this never happens either. Take $\kappa=l^2$.

For each group $J$ of rows introduce $\kappa$ formal rows $J_1,\dots,J_\kappa$, and for each group $Y$ of columns $\kappa$ formal columns $Y_1,\dots,Y_\kappa$. The list consists of three parts, each given by Lemma~\ref{lem:dense}. We describe them together with their use for a matrix $D$ carried by $\Gamma$.

\emph{Compressing the rows.} Let $J$ be a group of rows. For $x\in X$ let $s_x=\sum_{i\in J}D_{ix}$; then $|s_x|\le\kappa$ and $\sum_xs_x=0$. We distribute the $s_x$ over the formal rows of $J$: write down each $x$ with $s_x>0$ exactly $s_x$ times, one after the other, and assign the terms of this sequence cyclically to $J_1,J_2,\dots,J_\kappa$, beginning with $J_1$. Do the same with the $x$ such that $s_x<0$ and with the opposite sign, also beginning with $J_1$. The two sequences have the same length, and since $|s_x|\le\kappa$ no formal row receives $x$ twice. This gives a matrix $P$ with entries in $\{-1,0,1\}$ on the formal rows and on $X$, whose row sums are $0$ and such that $\sum_lP_{J_l,x}=s_x$. Apply Lemma~\ref{lem:dense} to the rows $J\cup\{J_1,\dots,J_\kappa\}$ and to the at most $gn^{1-\alpha}$ columns which have a neighbour in $J$; on the rows of $J$ only the places of $\Gamma$ are allowed, with their sign. The matrix equal to $D$ on $J$ and to $-P$ on the formal rows has zero margins, so it is generated.

\emph{Compressing the columns.} The matrix $P$ has zero margins, because $D$ has. For a formal row $J_l$ and a group $Y$ of columns let $s=\sum_{x\in Y}P_{J_l,x}$. Then $|s|\le\sum_{x\in Y}|\sum_{i\in J}D_{ix}|\le\kappa$. For fixed $Y$ the sum of these numbers over all formal rows is $0$. Distribute them in the same way over $Y_1,\dots,Y_\kappa$, such that the column sums are $0$. This gives a matrix $Q$ with entries in $\{-1,0,1\}$ on the formal rows and the formal columns, and with zero margins. For each $Y$ apply Lemma~\ref{lem:dense} to the columns $Y\cup\{Y_1,\dots,Y_\kappa\}$ and to the formal rows $J_l$ of the groups $J$ such that $\Gamma\cap(J\times Y)\ne\varnothing$. We generate $P$ on $Y$ and $-Q$ on the formal columns.

\emph{The central table.} Finally apply Lemma~\ref{lem:dense} to all formal rows $J_l$ and all formal columns $Y_l$, to generate $Q$.

The sum is $D$. A place in a row $J_l$ and a column $x\in X$ belongs to at most one table of the first part, with the entry $-P_{J_l,x}$, and to at most one of the second part, with the entry $P_{J_l,x}$. By Lemma~\ref{lem:dense} it is not used if this entry is $0$, and otherwise once with each sign. The same holds for the rows $J_l$ and the columns $Y_{l'}$ in the last two parts, with the entries of $Q$. So the sublist is clean. A row of $I$ belongs to one table of the first part, with at most $gn^{1-\alpha}$ columns. A column $x\in X$ belongs to at most $n^{1-\alpha}$ tables of the first part, with $O(g)$ rows, and to one of the second part, with at most $\kappa gn^{1-\alpha}$ rows. A formal row $J_l$ belongs to one table of the first part, to at most $gn^{1-\alpha}$ tables of the second part, with $O(g)$ columns, and to the central table, with $O(n/g)$ columns. The columns $Y_l$ belong to one table of the second part and to the central one. So by Lemma~\ref{lem:dense} each row and column is used at most $C(g^2n^{1-\alpha}+n/g)\log n\le CL$ times; this holds also for the formal rows and columns inside the tables. The number of rectangles is at most $C(n\cdot gn^{1-\alpha}+(n/g)^2)(\log n)^2$.
\end{proof}

\subsection{Sparse tables without formal rows and columns}

\begin{proposition}\label{prop:rect}
Let $\Gamma$ be as before, and let $\Phi\subset I\times X$ be a set of \emph{forbidden} places, disjoint from $\Gamma$, with at most $n^{1-\alpha}$ elements in each row and each column. For $n$ large there is a list of rectangles on $I\times X$ with the following properties.
\begin{enumerate}
\item[(a)] It generates all matrices carried by $\Gamma$.
\item[(b)] It uses the places of $\Gamma$ only with the given sign, and does not use the places of $\Phi$.
\item[(c)] Each place is used by $O(1)$ rectangles of the list. For each place $(i,x)$ and each row $j\ne i$ there is at most one rectangle $\rect{(i,x)}{(j,\cdot)}$ in the list, which uses $(i,x)$ positively, and at most one rectangle with rows $i$ and $j$ which uses $(i,x)$ negatively.
\item[(d)] Each row and each column contains at most $C_\alpha L$ used places.
\end{enumerate}
\end{proposition}
\begin{proof}
Start with the list $\Lis$ of Lemma~\ref{lem:sparse}. It is convenient to regard a place as an edge of the complete bipartite graph between rows and columns, and a positive use as the arc from the row to the column, a negative use as the arc from the column to the row. Then a rectangle is a directed cycle of length four, and a sum of cycles has zero margins.

\emph{Names for the formal rows and columns.} Attach to each formal row an element of $I$ and to each formal column an element of $X$, its \emph{image}, one after the other, always choosing an image for which the total number of uses is as small as possible at this moment. The number of uses is at most $4C_\alpha n^{2-2\alpha/3}(\log n)^2=O_\alpha(L|X|)$. So each element of $I$ and of $X$ is used at most $C_\alpha L$ times, counting the uses of the rows and columns of which it is the image. Rows of $I$ and columns of $X$ are their own images. We cannot simply replace the formal rows and columns by their images, because different places would coincide.

\emph{Private paths.} For each place $f$ used by $\Lis$ which is not in $I\times X$, let $i$ and $x$ be the images of its row and of its column. Choose a column $y_f\ne x$ and a row $k_f\ne i$, and replace the arc $i\to x$ by the path
\[
 i\to y_f\to k_f\to x,
\]
and the arc $x\to i$ by the inverse path. We choose the $y_f$, $k_f$ one after the other such that the three places $(i,y_f)$, $(k_f,y_f)$, $(k_f,x)$ are outside $\Gamma\cup\Phi$ and different from all the places chosen before for other $f$. We also require that no row and no column is chosen as $k_f$ or $y_f$ more than $C'L$ times. Since there are $O_\alpha(L|X|)$ choices to make, this excludes at most a quarter of the rows and of the columns, if $C'$ is large. The other conditions exclude at most $2n^{1-\alpha}+(C_\alpha+2C')L$ columns and at most twice as many rows, that is $o(|X|)$. So a choice is always possible.

Now each rectangle of $\Lis$ becomes a closed directed walk with at most $12$ arcs, in which no place occurs twice. Cut it at the rows and columns which it visits several times. We obtain directed cycles without repetitions, of length between $4$ and $12$. In a clean sublist of $\Lis$, replace each rectangle by the sum of the corresponding cycles. The places of a private path are used as often, and with the same signs, as the place $f$ which it replaces, up to a common sign. So each place is still used at most once with each sign, and the sum does not change on $I\times X$.

\emph{Back to rectangles.} Let
\[
 i_1\to x_1\to i_2\to x_2\to\dots\to i_l\to x_l\to i_1
\]
be one of these cycles, $2\le l\le6$. Choose a row $j$ which is not in the cycle, and replace the cycle by the rectangles
\[
 \rect{(i_h,x_h)}{(j,x_{h-1})}\qquad(h=1,\dots,l,\ x_0=x_l).
\]
Their sum is the cycle: the place $(i_h,x_h)$ is used positively, $(i_h,x_{h-1})$ negatively, and each place $(j,x_h)$ once with each sign. We choose the rows $j$ for all cycles of the whole list, one after the other, such that the places $(j,x_h)$ are not in $\Gamma\cup\Phi$ and are not used by any other cycle, private path or row $j'$ chosen before, and such that no row is chosen more than $C'L$ times. This is possible for the same reason, since each column is contained in $O_\alpha(L)$ cycles. The final list consists of the rectangles of all cycles.

\emph{Verification.} To generate a matrix carried by $\Gamma$, take the clean sublist of $\Lis$, and for each of its rectangles all the rectangles which come from its cycles. This is a clean sublist with the same sum. The places of $\Gamma$ are used as by $\Lis$. Each place belongs to a bounded number of cycles, and a row chosen as $j$ for a cycle is private on the columns of this cycle. So two rectangles which come from different cycles and use the same place $(i,x)$ of these cycles have different other rows $j$; and in one cycle a place is used only once. A place $(j,x_h)$ is used only for one cycle, once positively, with the other row $i_{h+1}$, and once negatively, with the other row $i_h$. This proves (c), and (d) follows from the choices.
\end{proof}

\section{Corrections which respect the labels}\label{sec:labels}

Now the columns are the vertices, that is, the elements of $A\cup B$, and the rows are the indices $i\in I$. Let $\Gamma\subset I\times(A\cup B)$ be a set of places with given signs. A \emph{table of defects} carried by $\Gamma$ is a matrix $D\in\{-1,0,1\}^{I\times(A\cup B)}$ which vanishes outside $\Gamma$, whose non-zero entries have the given signs, and such that
\begin{equation}\label{eq:defect}
 \sum_iD_{iv}=0\ (v\in A\cup B),\qquad\sum_{v\in A}D_{iv}=\sum_{v\in B}D_{iv}=0\quad\text{and}\quad\sum_{v\in A\cup B}D_{iv}\pi(v)=0\ (i\in I).
\end{equation}
The last condition is an equation in $H$. A \emph{balanced operation} between two indices $i\ne j$ is a matrix
\begin{equation}\label{eq:operation}
 (\bv_i-\bv_j)\Bigl(\sum_{l=1}^k(\bv_{x_l}-\bv_{y_l})\Bigr)^\T,\qquad\sum_{l=1}^k\bigl(\pi(x_l)-\pi(y_l)\bigr)=0 ,
\end{equation}
with $2k$ different vertices $x_1,y_1,\dots,x_k,y_k$, such that $x_l$ and $y_l$ are on the same side for each $l$. The pairs $(x_l,y_l)$ are part of the operation. It uses the places $(i,x_l)$ and $(j,y_l)$ positively, $(i,y_l)$ and $(j,x_l)$ negatively. If $\pi(x)\ne\pi(y)$, the rectangle $\rect{(i,x)}{(j,y)}$ is not a balanced operation; this is the difficulty of this section.

\begin{theorem}\label{thm:labels}
Let $\Gamma$ and a set $\Phi\subset I\times(A\cup B)$ disjoint from $\Gamma$ have at most $n^{1-0.99a}$ elements in each row and each column. For $n$ large there is a list of balanced operations, with $k\le C\log n$ in \eqref{eq:operation}, with the following properties.
\begin{enumerate}
\item[(a)] It generates all tables of defects carried by $\Gamma$.
\item[(b)] It uses the places of $\Gamma$ only with the given sign, and does not use the places of $\Phi$.
\item[(c)] Each place is used by $O(1)$ operations of the list. For each place $(i,x)$ and each index $j$ at most one operation between $i$ and $j$ uses $(i,x)$ positively.
\item[(d)] Each row and each column contains at most $n^{1-a/13}$ used places.
\end{enumerate}
\end{theorem}

The list depends on $\Gamma$, its signs, $\Phi$ and the labels, but not on $D$. If $H$ is trivial, the theorem is Proposition~\ref{prop:rect}, applied to the two sides. The idea of the proof is as follows. We apply Proposition~\ref{prop:rect} without regard to the labels, and compensate the wrong label $\pi(x)-\pi(y)$ of each rectangle by differences of labels from a small alphabet, namely the ``digits'' of $\pi(y)-\pi(x)$. In each row the digits which have been used have the total label $0$, but they need not cancel. We make them cancel with operations which exchange a digit for others, like the carries in an addition. Finally the same digits have been realised by different pairs of vertices, and this is corrected with Proposition~\ref{prop:rect} again.

\begin{proof}
Let $H$ be non-trivial.

\emph{The alphabet.} Write $H$ as a direct sum of cyclic groups. For a summand of order $m\ge2$ with generator $h$, let $l=\lfloor\log_2(m-1)\rfloor$, and introduce $l+1$ symbols, called \emph{digits}, with the values $h,2h,4h,\dots,2^lh$. Let $\Digits$ be the set of the digits of all summands. As $l+1\le2\log_2m$, there are at most $2\log_2n$ digits. All their values are different from $0$, and every element of $H$ is the sum of the values of a subset of $\Digits$. For $v\in\Z^\Digits$ let $\ev(v)\in H$ be the sum of the values with the multiplicities $v$.

\emph{The relations.} We need a basis of the group $\{v:\ev(v)=0\}$ with small coefficients. It is sufficient to consider one summand, with digits numbered $0,\dots,l$; then $\ev(v)=0$ if and only if $m$ divides $\sum_\nu2^\nu v_\nu$. Consider the relations
\[
 \gamma_\nu=2\bv_\nu-\bv_{\nu+1}\quad(0\le\nu<l),\qquad\gamma_*\quad\text{with}\quad\sum_\nu2^\nu(\gamma_*)_\nu=m ,
\]
where $\gamma_*=2\bv_l$ if $m=2^{l+1}$, and otherwise $\gamma_*$ is given by the binary digits of $m<2^{l+1}$. Let $\ev(v)=0$ and $\norm v=\max|v_\nu|$. The coefficient of $\gamma_*$ must be $c_*=\frac1m\sum_\nu2^\nu v_\nu$, and $|c_*|\le2\norm v$ because $\sum_\nu2^\nu<2m$. Then $v'=v-c_*\gamma_*$ satisfies $\sum_\nu2^\nu v'_\nu=0$ and $\norm{v'}\le5\norm v$, and $v'=\sum_\nu c_\nu\gamma_\nu$ if and only if $v'_0=2c_0$, $v'_\nu=2c_\nu-c_{\nu-1}$ for $0<\nu<l$, and $v'_l=-c_{l-1}$. These equations determine $c_0,c_1,\dots$ successively; the numbers obtained are integers and satisfy the last equation because $\sum_\nu2^\nu v'_\nu=0$, and $|c_\nu|\le\frac12(5\norm v+|c_{\nu-1}|)\le5\norm v$. So \emph{every $v$ with $\ev(v)=0$ is in exactly one way an integer combination of the relations, and the coefficients are at most $5\norm v$}. By uniqueness they are additive functions of $v$. Let $\Rel$ be the set of the relations of all summands; $|\Rel|=|\Digits|$. The sum of the absolute values of the entries of a relation is at most $C\log n$.

\emph{Main operations.} Apply Proposition~\ref{prop:rect} with $\alpha=0.99a$ to the two tables $I\times A$ and $I\times B$, and to the parts of $\Gamma$ and $\Phi$ in them. Let $\Lis_0$ be the union of the two lists, let $\Gamma_0\supset\Gamma$ be the union of $\Gamma$ and of the set of all places which are used, and let $L_0=C n^{1-0.33a}(\log n)^2$; then $\Gamma_0$ has at most $L_0$ elements in each row and column, and each index occurs in at most $L_0$ rectangles, if $C$ is large. We add to each rectangle $\rect{(i,x)}{(j,y)}$ of $\Lis_0$ a formal term
\[
 (\bv_i-\bv_j)v^\T,\qquad v\in\{0,1\}^\Digits,\quad\ev(v)=\pi(y)-\pi(x).
\]
Here the digits are formal columns. Let $D$ be a table of defects carried by $\Gamma$. Its restrictions to $A$ and $B$ have zero margins, so $D$ is the sum of a clean sublist of $\Lis_0$. Let $w_i\in\Z^\Digits$ be the sum of the terms added in the row $i$ to the rectangles of this sublist. Then
\[
 \norm{w_i}\le L_0,\qquad\sum_iw_i=0,\qquad\ev(w_i)=0 .
\]
For the last equation note that the rectangles add up to $D$, so $\ev(w_i)=-\sum_vD_{iv}\pi(v)=0$ by \eqref{eq:defect}.

\emph{Carries.} Write $-w_i=\sum_{\gamma\in\Rel}c_{i,\gamma}\gamma$. Then $|c_{i,\gamma}|\le5L_0$, and $\sum_ic_{i,\gamma}=0$ for each $\gamma$. For each $\gamma$ we prepare a list of formal operations $(\bv_i-\bv_j)\gamma^\T$ from which all such families $(c_{i,\gamma})_i$ can be realised. Take the graph of Lemma~\ref{lem:halving} for a set $J$ with $n\lceil5L_0\rceil$ elements, attach $\lceil5L_0\rceil$ elements of $J$ to each index $i$, and distribute the formal vertices over the indices as evenly as possible. For each arc between vertices which belong to different indices $i,j$, put $(\bv_i-\bv_j)\gamma^\T$ into the list. If $(c_{i,\gamma})_i$ is given, let $f\in\{-1,0,1\}^J$ have, for each $i$, exactly $|c_{i,\gamma}|$ non-zero values on the elements attached to $i$, all with the sign of $c_{i,\gamma}$. The arcs of the lemma give operations with the sum $\sum_ic_{i,\gamma}\bv_i\gamma^\T$. For each $\gamma$, each index occurs in $O(L_0\log n)$ operations of this list. After the main operations and the carries, the sum of all terms in the formal columns is $0$, in each row and for each digit.

\emph{Realisation of the digits.} We call each unit of a formal term $\pm\bv_s$, $s\in\Digits$, in a main operation or in a carry an \emph{occurrence} of the digit $s$; so a coefficient $2$ gives two occurrences. An occurrence has two indices $i,j$, and opposite signs in the two rows. Each index has at most $L_1=CL_0(\log n)^3$ occurrences. Let
\[
 M=\Bigl\lfloor\frac n{8|\Digits|}\Bigr\rfloor\ge\frac n{17\log_2n}.
\]
For each $s\in\Digits$ choose a set $\Pairs_s$ of $M$ ordered pairs $P=(P^+,P^-)$ of elements of $A$ such that $\pi(P^+)-\pi(P^-)$ is the value of $s$, and such that all pairs, for all $s$, are disjoint. This is possible: since each label occurs $b$ times on $A$, there is a permutation of $A$ which adds the value of $s$ to all labels; it has no fixed point, and gives $n$ pairs. Each element of $A$ is in two of them, and at most $n/4$ elements are used in all, so at most $n/2$ of the $n$ pairs are excluded at any moment.

To each occurrence of $s$, with indices $i$ and $j$, we attach a pair $P\in\Pairs_s$, and replace $\bv_s$ by $\bv_{P^+}-\bv_{P^-}$. We require that $(i,P^\pm)$ and $(j,P^\pm)$ are not in $\Gamma_0\cup\Phi$, and that $P$ has not been attached to another occurrence with one of the indices $i,j$. These conditions exclude at most $C(L_0+n^{1-0.99a}+L_1)=o(M)$ pairs. Among the others we choose a pair which has been used as rarely as possible; so each pair is attached to at most $CnL_1/M+1\le CL_1\log n$ occurrences. Now the main operations and the carries have become balanced operations \eqref{eq:operation} with $k\le C\log n$: the sum of the labels is $\pi(x)-\pi(y)+\ev(v)=0$ in the first case and $\ev(\gamma)=0$ in the second one, and the vertices are different by construction.

\emph{Equalisation of the pairs.} For a digit $s$ let $Z^s$ be the matrix with the rows $i\in I$ and the columns $P\in\Pairs_s$ whose entry $Z^s_{iP}$ is the sum of the signs in the row $i$ of the occurrences which are attached to $P$ and belong to the operations used for $D$. By construction each place $(i,P)$ belongs to at most one occurrence of the whole list. So $Z^s$ has entries in $\{-1,0,1\}$, and each place has only one possible sign, known in advance. The column sums of $Z^s$ are $0$, because each occurrence has opposite signs in its two rows. The row sums are $0$, because the formal terms cancel. We apply Proposition~\ref{prop:rect} to the table $I\times\Pairs_s$, with $\alpha=a/4$, to generate $-Z^s$. The set $\Gamma^s$ consists of all places $(i,P)$ which belong to an occurrence of the list, with the opposite signs; it has at most $L_1$ elements in each row and at most $CL_1\log n$ in each column, and both are at most $n^{1-a/4}$. The forbidden places are the $(i,P)$ such that $(i,P^+)$ or $(i,P^-)$ is in $\Gamma_0\cup\Phi$; they are not in $\Gamma^s$, and there are $O(L_0+n^{1-0.99a})$ of them in each row and column. In the resulting rectangles $\rect{(i,P)}{(j,P')}$ we replace $\bv_P$ by $\bv_{P^+}-\bv_{P^-}$. This gives balanced operations with $k=2$ and the pairs $(P^+,P'^+)$ and $(P'^-,P^-)$, because $\pi(P^+)-\pi(P^-)=\pi(P'^+)-\pi(P'^-)$.

\emph{Verification.} The list consists of the main operations, the carries, and the operations of the last step for all digits. For $D$ as above, the operations chosen add up to $D+\sum_s Z^s-\sum_sZ^s=D$, where $Z^s$ is regarded as a matrix on $I\times A$. The places of $\Gamma_0$ are used only by the rectangles of $\Lis_0$, so (b), (c) and the property of being clean hold for them. Consider a place $(i,P^+)$ or $(i,P^-)$ outside $\Gamma_0$. An operation uses $(i,P^+)$ with the same sign as $(i,P)$, and $(i,P^-)$ with the opposite sign. If $(i,P)\in\Gamma^s$, it belongs to one occurrence, and is used in the last step only with the opposite sign. If this occurrence is not chosen, then $Z^s_{iP}=0$, and the clean sublist of the last step does not use $(i,P)$, as only one sign is available; if it is chosen, this sublist uses $(i,P)$ once, with the opposite sign. If $(i,P)\notin\Gamma^s$, only the last step uses it. So the sublist is clean. For (c) recall that part (c) of Proposition~\ref{prop:rect} holds for positive and for negative uses; the latter are needed for the places $(i,P^-)$. Finally the occurrences use at most $2L_1$ places in each row and $CL_1\log n$ in each column, and $L_0,L_1\le n^{1-0.33a+o(1)}$. With the operations of the last step, each row and each column contains at most $C|\Digits|n^{1-a/12}(\log n)^2$ used places outside $\Gamma_0$, which proves (d).
\end{proof}

\section{Realising one operation}\label{sec:paths}

\subsection{The statement}
Consider a balanced operation \eqref{eq:operation} between two indices $i$ and $j$, with $k\le C\log n$ pairs $(x_l,y_l)$. We want to realise it in the table: the class $i$ should lose the vertices $x_l$ and gain the vertices $y_l$, the class $j$ the converse, and the sets of colours should not change. Suppose that for each $l$ we are given two cells
\[
 e_l=\{x_l,u_l,a_l\},\qquad f_l=\{y_l,v_l,d_l\},\qquad a_l,d_l\in C,
\]
the \emph{initial cells}. So $u_l$ and $v_l$ are on the same side, opposite to the side of $x_l$ and $y_l$. We think of $e_l$ as belonging to the class $i$ and of $f_l$ as belonging to the class $j$.

\begin{lemma}\label{lem:paths}
Suppose that the $4k$ vertices $x_l,y_l,u_l,v_l$ are different, and that the $2k$ colours $a_l,d_l$ are different. Let $\ell=(\log n)^2$. For $n$ large there is a probability distribution on the pairs $(\mathcal O,\mathcal I)$ of disjoint sets of cells such that the following holds.
\begin{enumerate}
\item[(a)] Always, $\{e_1,\dots,e_k\}\cup\mathcal I$ and $\{f_1,\dots,f_k\}\cup\mathcal O$ are matchings with the same set of colours. The first one covers $x_1,\dots,x_k$ and not $y_1,\dots,y_k$, the second one covers $y_1,\dots,y_k$ and not $x_1,\dots,x_k$, and every other vertex is covered by both of them or by none.
\item[(b)] Always, $|\mathcal O|=|\mathcal I|\le C\ell$.
\item[(c)] A given name different from the $u_l,v_l,a_l,d_l$ is contained in a cell of $\mathcal O\cup\mathcal I$ with probability at most $C\ell/n$. A given cell belongs to $\mathcal O\cup\mathcal I$ with probability at most $C\ell/n$, and with probability at most $C\ell/n^2$ if it contains none of the names $u_l,v_l,a_l,d_l$.
\end{enumerate}
\end{lemma}

If the cells of $\mathcal I$ are put into the class $i$ and those of $\mathcal O$ into the class $j$, then the exchange of the two matchings in (a) realises the operation. We construct $\mathcal O\cup\mathcal I$ as a union of $k$ disjoint paths in the complete bipartite graph, one from $u_l$ to $v_l$ for each $l$, with an even number of edges; $\mathcal O$ consists of the edges of odd rank, and $\mathcal I$ of those of even rank. Together with $e_l$ and $f_l$ we get a path from $x_l$ to $y_l$ whose edges belong alternately to the classes $i$ and $j$. So all requirements of (a) on the vertices are satisfied if the paths are disjoint, have no repeated vertices, and avoid the $x_l$ and $y_l$. The difficulty is in the colours. They are treated for all pairs together, as follows.

\subsection{The common colours}
Let $\zeta_l=\pi(x_l)-\pi(y_l)$. By \eqref{eq:operation} the sum of all $\zeta_l$ is $0$. Divide $\{1,\dots,k\}$ into non-empty subsets on which the sum of the $\zeta_l$ is $0$ and which are minimal with this property. Write each of them as a cyclic sequence $(l_1,\dots,l_\rho)$ in an arbitrary order. For each subset choose independently a label $\eta_1\in H$, uniformly at random, let $\eta_{h+1}=\eta_h-\zeta_{l_h}$, and let $\lambda_{l_h}$ be a random colour with the label $\eta_h$; all these choices are uniform and independent. Put $\mu_{l_h}=\lambda_{l_{h+1}}$, where $l_{\rho+1}=l_1$. Then for all $l$
\begin{equation}\label{eq:lambdamu}
 \pi(\lambda_l)-\pi(\mu_l)=\zeta_l,\qquad\{\lambda_1,\dots,\lambda_k\}=\{\mu_1,\dots,\mu_k\}.
\end{equation}
Each $\lambda_l$ is uniformly distributed on $C$. The labels $\eta_1,\dots,\eta_\rho$ of one subset are different: if two of them were equal, the sum of the $\zeta$ between them would be $0$, contrary to the minimality. The $\lambda_l$ of different subsets are independent. So with probability $1-O(k^2/n)$ the colours $\lambda_1,\dots,\lambda_k$ are different from each other and from all $a_l,d_l$. We call them the \emph{common colours}. The path from $u_l$ to $v_l$ will have
\begin{equation}\label{eq:parities}
 \begin{aligned}
 &\text{on the edges of odd rank the colours }a_l,\ \mu_l\text{ and certain others,}\\
 &\text{on the edges of even rank the colours }d_l,\ \lambda_l\text{ and the same others,}
 \end{aligned}
\end{equation}
where the others are different for different $l$. Then the two sets in (a) have the same colours, namely all $a_l$, $d_l$, $\lambda_l$ and the others.

\subsection{Proof of Lemma~\ref{lem:paths} for abelian groups}
Let $G$ be abelian. Then $H=G$ and $\pi$ is the identity; we write $G$ additively, and denote names of different kinds by elements of $G$. A cell is a triple $(x,y,x+y)$, and following an edge of colour $z$ from a vertex $w$ leads to the vertex $z-w$ on the other side. We have $\zeta_l=x_l-y_l\ne0$. Omit the index $l$. As $u=a-x$ and $v=d-y$, \eqref{eq:lambdamu} gives
\begin{equation}\label{eq:abeliansum}
 v-u=d-a+\lambda-\mu .
\end{equation}
Choose a colour $f$ uniformly at random, independently for each $l$ and of the common colours, and start from $u$ along the edges with the colours
\[
 f,\ d,\ a,\ \lambda,\ \mu,\ f .
\]
This leads successively to the vertices
\[
 f-u,\quad d-f+u,\quad a-d+f-u,\quad\lambda-a+d-f+u,\quad f-v,\quad v,
\]
where the last two are computed with \eqref{eq:abeliansum}. So the path ends in $v$, for every $f$, and \eqref{eq:parities} holds with $f$ as the only other colour.

The five vertices inside the path are uniformly distributed, given the common colours, because of $f$. On the side of $u$ there are $d-f+u$ and $\lambda-a+d-f+u$, which are different if $\lambda\ne a$. On the other side there are $f-u$, $a-d+f-u$ and $f-v$; they are different because $a\ne d$, $u\ne v$, and $v-u=d-a$ would mean that $\lambda=\mu$, which is excluded by $\zeta\ne0$. Inside vertices of paths with different $l$ are independent, given the common colours. So the probability that two of them coincide, or that one of them is equal to one of the $x_l,y_l,u_l,v_l$, is $O(k^2/n)$; and the same is true for the event that two of the colours $f_l$ coincide or that one of them is equal to one of the $a_l,d_l,\lambda_l$. We condition on the event that nothing of this kind happens, and that the common colours are different from each other and from the $a_l,d_l$. This event has probability $1-O((\log n)^2/n)$, so that conditioning multiplies probabilities by at most $2$. Now (a) holds, and (b) with $|\mathcal O|=3k$. Every vertex inside a path and all colours $f_l,\lambda_l$ are uniformly distributed before the conditioning, which gives the first part of (c), and also the second part, since each cell of the paths contains one of these names. A cell without the names $u_l,v_l,a_l,d_l$ can only be the fourth or the fifth cell of a path. The fourth cell is determined by its colour $\lambda$ and the vertex $a-d+f-u$, which are independent and uniform; so it is a given cell with probability $n^{-2}$. The same holds for the fifth one, with $\mu$ and $f-v$.\qed

\medskip
For general groups the lemma is proved in Section~\ref{sec:groups}. Until then we use only the statement.

\section{Installing the corrections}\label{sec:installation}

We return to the setting of Sections~\ref{sec:reductions} and~\ref{sec:closing}. Suppose that the random sets $E_0$, $C_i$, $R_i$ and $T_i$ satisfy
\begin{equation}\label{eq:sizes}
 d_{E_0}(v),\ |C_i|\le2pn,\qquad|R_i|,|T_i|,\ |\{i:v\in R_i\cup T_i\}|\le6tn\qquad(\text{all names }v,\ i\in I).
\end{equation}
Let $\Gamma=\{(i,v):v\in R_i\cup T_i\}$, with the sign $+$ for $v\in T_i$ and the sign $-$ for $v\in R_i$.

\begin{proposition}\label{prop:install}
There are disjoint rainbow sets $P_i\subset E\setminus E_0$ $(i\in I)$ of cells with the following properties.
\begin{enumerate}
\item[(a)] All names in the cells of $P_i$ belong to $V_i$, and $C(P_i)\cap C_i=\varnothing$. A vertex $v$ has $d_{P_i}(v)=0$ if $v\in R_i$, $d_{P_i}(v)=2$ if $v\in T_i$, and $d_{P_i}(v)\in\{0,1\}$ otherwise.
\item[(b)] $|P_i|\le\sqrt q\,n$ for all $i$, and $\sum_id_{P_i}(v)\le C\sqrt q\,n$ for all names $v$.
\item[(c)] For every table of defects $D$ carried by $\Gamma$ there is another partition of $\bigcup_iP_i$ into rainbow sets $P'_i$ with $C(P'_i)=C(P_i)$ and $d_{P'_i}(v)=d_{P_i}(v)-D_{iv}$ for all $i\in I$ and all vertices $v$.
\end{enumerate}
\end{proposition}

The sets $P_i$ do not depend on $D$. The property (c) is all that we need from Sections~\ref{sec:corrections} to~\ref{sec:paths}.

\begin{proof}
Apply Theorem~\ref{thm:labels} to $\Gamma$, where $\Phi$ is the set of the pairs $(i,v)$ which are not admissible. Let $\Lis$ be the resulting list. For $i\in I$ let $W_i$ be the set of the vertices $v$ such that $(i,v)$ is in $\Gamma$ or is used by $\Lis$. Then
\[
 |W_i|\le2qn,\qquad|\{i:v\in W_i\}|\le2qn,
\]
and each index occurs in at most $Cqn$ operations of $\Lis$, since each place is used $O(1)$ times.

\emph{The initial cells.} For each $i\in I$ and $x\in W_i\setminus R_i$ we choose a cell $e(i,x)\in E$ containing $x$, and if $x\in T_i$ a second one $e'(i,x)$. The cell $e(i,x)$ will be the initial cell of \emph{all} operations of $\Lis$ which use $(i,x)$ positively; so for these operations $i$ is one of the two indices, and $x$ is one of the vertices which the class $i$ loses. Let $J(i,x)$ be the set consisting of $i$ and of the other indices of these operations. We say that the vertex $u\ne x$ and the colour of $e(i,x)$ are \emph{listed} at each index $j\in J(i,x)$, and that those of $e'(i,x)$ are listed at $i$. We require the following.
\begin{enumerate}
\item For each $j$ the names listed at $j$, coming from different cells, are different. They belong to $V_j$, and not to $W_j\cup C_j$.
\item All cells chosen are different, and not in $E_0$.
\item Each name is listed because of at most $C_1qn$ cells, where $C_1$ is a large constant.
\end{enumerate}
Such a choice is possible. By part (c) of Theorem~\ref{thm:labels}, a cell $e(i,x)$ whose names are listed at $j\ne i$ corresponds to an operation which uses $(j,x)$ negatively. So at most $C|W_j|\le Cqn$ cells have names listed at $j$. We choose the cells one after the other. For $(i,x)$ there are $n-O(K)$ cells of $E$ containing $x$. The condition (1), for the $O(1)$ indices $j\in J(i,x)$, excludes at most $C(q+p)n+O(K)$ of them. At most $2pn$ are in $E_0$; and at most $C(1+C_1)qn$ have been chosen before, because $x\in W_{i'}$ for at most $2qn$ indices $i'$. For (3) we exclude the names which have already been listed because of $C_1qn$ cells; as at most $4qn^2$ cells are chosen in all, there are at most $n/8$ such names of each kind, if $C_1$ is large. So more than $n/2$ cells are left.

\emph{The paths.} Now take the operations of $\Lis$ one after the other. Consider an operation between $i$ and $j$ in the form \eqref{eq:operation}. Its initial cells are $e_l=e(i,x_l)$ and $f_l=e(j,y_l)$. The vertices $x_l,y_l$ belong to $W_i\cap W_j$, and the names $u_l,v_l,a_l,d_l$ are listed at $i$ and at $j$; by (1) the assumptions of Lemma~\ref{lem:paths} are satisfied. We choose $(\mathcal O,\mathcal I)$ in the support of the distribution of the lemma such that the following is avoided. Here a name is called \emph{free} if it is contained in a cell of $\mathcal O\cup\mathcal I$ and is not one of the $u_l,v_l,a_l,d_l$.
\begin{enumerate}
\item[(i)] A free name is not in $V_i\cap V_j$, or in $W_i\cup W_j\cup C_i\cup C_j$, or listed at $i$ or $j$, or was a free name in an operation chosen before which involves $i$ or $j$.
\item[(ii)] A free name has already been a free name of at least $\frac12\sqrt q\,n$ operations.
\item[(iii)] A cell of $\mathcal O\cup\mathcal I$ is not in $E\setminus E_0$, or is an initial cell $e(i',x)$ or $e'(i',x)$, or was used in an operation before.
\end{enumerate}
We estimate the probabilities with part (c) of the lemma. Each index occurs in at most $Cqn$ operations, each of which has at most $C\ell$ free names. So at most $C(p+q\ell)n$ names are excluded by (i). The total number of free names in all operations is at most $Cqn^2\ell$, so that at most $C\sqrt q\,\ell n$ names are excluded by (ii). Hence (i) or (ii) occurs with probability at most $C(p+\sqrt q\,\ell)\ell=o(1)$. By (ii), (3) and the bound on the $W_i$, each name is contained in at most
\[
 K+2pn+C(1+C_1)qn+C\sqrt q\,n\le C(p+\sqrt q)n
\]
cells which are excluded by (iii): it is listed because of $O(qn)$ initial cells, and each of them is used for $O(1)$ operations. So the cells excluded by (iii) which contain one of the at most $4k$ names $u_l,v_l,a_l,d_l$ contribute at most $Ck(p+\sqrt q)n\cdot\ell/n$ to the probability of (iii), and the at most $C(p+\sqrt q)n^2$ others at most $C(p+\sqrt q)\ell$. All this is $o(1)$, because $q=n^{-a/13}$ and $\ell=(\log n)^2$. So there is an admissible choice.

\emph{The sets $P_i$.} Let $P_i$ consist of the cells $e(i,x)$ for $x\in W_i\setminus R_i$, of the cells $e'(i,x)$ for $x\in T_i$, and, for each operation between $i$ and another index as above, of the set $\mathcal I$ or $\mathcal O$ which belongs to $i$. These sets are disjoint. We determine the degrees of the vertices in $P_i$. No free name and no name listed at $i$ is in $W_i$. So a vertex of $W_i$ is contained only in the cells $e(i,x)$, $e'(i,x)$ which were chosen for it, and its degree is $0$ on $R_i$, $2$ on $T_i$ and $1$ on the rest of $W_i$. A free vertex of an operation involving $i$ is contained in one cell of $P_i$, by part (a) of Lemma~\ref{lem:paths} and by (i). Finally let $u$ be a vertex listed at $i$. It was listed because of only one cell. If this is $e(i,x)$ or $e'(i,x)$, then $u$ is contained in this cell of $P_i$. The operations with initial cell $e(i,x)$ put the other cell containing $u$ into the class of the other index. If $u$ is listed at $i$ because of a cell $e(j,x)$ with $j\ne i$, then by part (c) of Theorem~\ref{thm:labels} there is exactly one operation between $j$ and $i$ which uses $(j,x)$ positively, and it puts one cell containing $u$ into the class $i$. So the degree of $u$ is $1$. The same arguments show that each colour occurs at most once in $P_i$, and that $P_i$ has no colour in $C_i$. This proves (a).

We have $|P_i|\le4qn+Cqn\ell\le\sqrt q\,n$. A name is contained in at most $C(1+C_1)qn+C\sqrt q\,n$ cells of $\bigcup_iP_i$ by (3) and (ii). This proves (b).

\emph{The modification.} Let $D$ be a table of defects carried by $\Gamma$, and choose a clean sublist of $\Lis$ with sum $D$. For each operation of this sublist, with the notation above, exchange the sets
\[
 \{e_1,\dots,e_k\}\cup\mathcal I\subset P_i\qquad\text{and}\qquad\{f_1,\dots,f_k\}\cup\mathcal O\subset P_j
\]
between the two classes. Different operations of the sublist concern disjoint sets of cells: the cells of the paths belong to one operation only, and an initial cell $e(i,x)$ is used only if $(i,x)$ is used positively, which happens at most once in the sublist. So we can make all exchanges simultaneously. By part (a) of Lemma~\ref{lem:paths} each exchange preserves the sets of colours of the two classes; and it changes the degrees in the class $i$ by $\sum_l(\bv_{y_l}-\bv_{x_l})$ and in the class $j$ by the opposite, that is, by the negative of the operation. The sum of all changes is $-D$.
\end{proof}

\section{Proof of Theorem~\ref{thm:completion}}\label{sec:proof}

We prove the lower bound in the setting of Section~\ref{ss:setting}. Choose the random sets $E_0,C_i,R_i,T_i$ such that the conclusion of Theorem~\ref{thm:closing} holds, together with \eqref{eq:sizes}, and that for all $i\in I$, $X\in\{A,B\}$ and all names $v$ the numbers
\begin{equation}\label{eq:sizes2}
 \begin{gathered}
 |R_i\cap X|-|T_i\cap X|,\qquad|C_i|,\qquad d_{E_0}(v),\\
 \textstyle\sum_i(\ind_{\{v\in R_i\}}-\ind_{\{v\in T_i\}})\ \text{ if }v\in A\cup B,\qquad|\{i:v\in C_i\}|\ \text{ if }v\in C
 \end{gathered}
\end{equation}
differ from $pn$ by at most $\sqrt n\log n$. By Hoeffding's inequality, applied to $R_i$ and $T_i$ separately, this has probability $1-o(1)$; recall that $r-t=p$. Let $P_i$ be the sets of Proposition~\ref{prop:install}. All these sets are now fixed.

\subsection{The available resources}
We delete from $\hyp_0$ the following resources, and all assignments which contain them:
\begin{itemize}
\item the cells which are not in $E$, or are in $E_0$ or in some $P_i$;
\item the pairs $(i,v)$ such that $v\in U_i$, or $v\in R_i\cup C_i$, or $v$ is a name in a cell of $P_i$.
\end{itemize}
Let $\hyp$ be the remaining hypergraph. We verify the assumptions of Lemma~\ref{lem:weights} with $\vartheta=\theta$. By \eqref{eq:sizes}, \eqref{eq:sizes2} and Proposition~\ref{prop:install}(b), a remaining cell loses at most $3K+C(t+p+\sqrt q)n$ indices through its three names, hence at most $\theta n$ if $C_0$ is large in \eqref{eq:parameters}. In the same way a remaining pair $(i,v)$ loses at most $\theta n$ cells: those which are deleted and contain $v$, and those which contain one of the names deleted for $i$. So all remaining degrees are at least $(1-\theta)n$.

For \eqref{eq:defects} we count the resources which remain. Let $i\in I$ and $X\in\{A,B\}$. By Proposition~\ref{prop:install}(a) the cells of $P_i$ cover $|P_i|-|T_i\cap X|$ vertices in $X$, and none of $R_i$. So the number of remaining pairs $(i,x)$ with $x\in X$ is
\[
 |V_i\cap X|-|R_i\cap X|-|P_i|+|T_i\cap X|=|V_i\cap X|-|P_i|-pn+O(\sqrt n\log n).
\]
For the colours it is $|V_i\cap C|-|C_i|-|P_i|$, which is the same up to $O(\sqrt n\log n)$ by \eqref{eq:margins}. Now let $v$ be a name and $d=\sum_id_{P_i}(v)$. The number of remaining cells containing $v$ is $d_E(v)-d_{E_0}(v)-d=d_E(v)-pn-d+O(\sqrt n\log n)$. The number of remaining pairs $(i,v)$ is, for a vertex $v$,
\[
 |\{i:v\in V_i\}|-\sum_i\ind_{\{v\in R_i\}}-\Bigl(d-\sum_i\ind_{\{v\in T_i\}}\Bigr)=d_E(v)-pn-d+O(\sqrt n\log n),
\]
and the same for a colour. So \eqref{eq:defects} holds with $\xi=n^{-1/3}$, and Lemma~\ref{lem:weights} gives weights $w=(1+O(\theta))/n$ on the edges of $\hyp$ whose margins differ from $1$ by at most $11n^{-1/3}\le n^{-1/4}$ on all remaining resources.

\subsection{The outcomes of the greedy procedure}
Apply Proposition~\ref{prop:greedy} to $\hyp$. The number of its vertices is $4n^2(1-O(\theta))$. As sets $S$ we take, among the remaining resources, for each index $i$ the pairs $(i,v)$ with $v\in A\cup B$, with $m=2n$, and those with $v\in C$, with $m=n$; for each name $v$ the pairs $(i,v)$, and the cells containing $v$, with $m=n$. We obtain at least
\begin{equation}\label{eq:outcomes}
 \exp\bigl(n^2(\log n-3-O(\theta\log n))\bigr)
\end{equation}
matchings $M$ of $\hyp$, with $n^2(1-O(\theta))$ edges, which leave uncovered at most $\beta n$ of the resources in each of these sets.

\subsection{Completing an outcome}
Let $M$ be one of these matchings. Let $N_i$ be the union of $P_i$ and of the cells $e$ with $(i,e)\in M$. The sets $N_i$ are disjoint and rainbow, their names are in $V_i$, and a vertex has the degree $0$ in $N_i$ if it is in $R_i$, $2$ if it is in $T_i$, and $0$ or $1$ otherwise. Put
\[
 \widehat E=E\setminus\bigcup_iN_i,\qquad\widehat V_i=\{v\in V_i\cap(A\cup B):d_{N_i}(v)=0\},\qquad\widehat C_i=(V_i\cap C)\setminus C(N_i).
\]
Then $E_0\subset\widehat E$, $R_i\subset\widehat V_i$ and $C_i\subset\widehat C_i$. The elements of $\widehat V_i\setminus R_i$ and of $\widehat C_i\setminus C_i$ correspond to resources $(i,v)$ which are not covered by $M$; so \eqref{eq:excess} holds. By definition
\[
 d_{N_i}(v)=1-\ind_{\{v\in\widehat V_i\}}+\ind_{\{v\in T_i\}}\quad(v\in V_i\cap(A\cup B)),\qquad d_{N_i}(z)=1-\ind_{\{z\in\widehat C_i\}}\quad(z\in V_i\cap C).
\]
Summing over $i$, and using that $d_E(v)=|\{i:v\in V_i\}|$, we obtain \eqref{eq:exact}. So Theorem~\ref{thm:closing} gives a partition of $\widehat E$ into matchings $F_i$.

Consider the sets $N_i\cup F_i$. They form a partition of $E$. In the class $i$ each colour of $V_i$ occurs exactly once, and no other one; so $|N_i\cup F_i|=|V_i\cap C|$. A vertex $v\in V_i$ has the degree $1+D_{iv}$, where
\[
 D_{iv}=\ind_{\{v\in T_i\}}-\ind_{\{v\in\widehat V_i\setminus V(F_i)\}},\qquad\widehat V_i\setminus V(F_i)\subset R_i ,
\]
and a vertex $v\in U_i$ has the degree $0$; put $D_{iv}=0$ in this case. We show that $D$ is a table of defects carried by $\Gamma$. The support and the signs are right. For $X\in\{A,B\}$ each cell contains one vertex of $X$, so
\[
 \sum_{v\in V_i\cap X}(1+D_{iv})=|N_i\cup F_i|=|V_i\cap C|=|V_i\cap X| ,
\]
and the row sums of $D$ on each side are $0$. The column sums are $0$ since $\sum_{i:v\in V_i}(1+D_{iv})=d_E(v)=|\{i:v\in V_i\}|$. Finally we sum \eqref{eq:label} over the cells of the class $i$:
\[
 \sum_{v\in V_i\cap(A\cup B)}(1+D_{iv})\pi(v)=\sum_{z\in V_i\cap C}\pi(z).
\]
By \eqref{eq:balance}, $\sum_{v\in V_i}\sgn(v)\pi(v)=\sigma-\sigma=0$. So $\sum_vD_{iv}\pi(v)=0$. \emph{This is the only place where the balance condition is used.}

By Proposition~\ref{prop:install}(c) the cells of $\bigcup_iP_i$ can be redistributed into sets $P'_i$ with the same colours, such that the degree of $v$ in the class $i$ changes by $-D_{iv}$. After this modification each vertex of $V_i$ has the degree $1$ in the class $i$, and each colour of $V_i$ still occurs exactly once. So we have a partition of $E$ into partial transversals which cover exactly the sets $V_i$, as desired.

\subsection{The number of families}
We regard the resulting family as the set of the $|E|$ assignments $(i,e)$ such that $e$ belongs to the class $i$. The assignments of $M$ have not been changed, so $M$ is a subset of this set with at least $|E|-C\theta n^2$ elements. Hence a given family is obtained from at most
\[
 \sum_{l\le C\theta n^2}\binom{n^2}l\le\exp(C\theta n^2\log n)
\]
of the matchings $M$. With \eqref{eq:outcomes} the number of families is at least $\exp(n^2(\log n-3-C\theta\log n))$. As $\theta=C_0n^{-a/26}$, this proves the lower bound in Theorem~\ref{thm:completion}, with $c=a/27$. For abelian groups the proof is complete, and for general groups it remains to prove Lemma~\ref{lem:paths}.\qed

\section{Paths in general groups}\label{sec:groups}

In this section we prove Lemma~\ref{lem:paths} for an arbitrary group $G$, written multiplicatively. The path from $u_l$ to $v_l$ can no longer be given explicitly, because the order of the colours matters. We use long random paths whose end is almost uniformly distributed among the vertices which are not excluded by the labels.

\subsection{A walk on pairs of vertices}
For a colour $z$, following the edge of colour $z$ leads from $x\in A$ to $x^{-1}z\in B$ and from $y\in B$ to $zy^{-1}\in A$. Consider the Markov chain on $A\times B$ which goes from $(x,y)$ to
\begin{equation}\label{eq:walk}
 (zy^{-1},\,x^{-1}z),\qquad z\in C\text{ uniformly distributed}.
\end{equation}
So the two vertices follow the edges of the same random colour, and then they are written in the order given by their sides. This chain was used in \cite{EMMq} to define a quasirandomness condition for Latin squares; for groups its norm is computed there. By \eqref{eq:label} it preserves the difference $\pi(x)-\pi(y)$. For $h\in H$ let $\Omega_h$ be the set of the pairs $(x,y)$ with $\pi(x)-\pi(y)=h$. It has $nb$ elements.

\begin{lemma}\label{lem:gap}
For $m\ge0$ and two pairs $\omega,\omega'$ in the same set $\Omega_h$, the probability that the chain leads from $\omega$ to $\omega'$ in $m$ steps differs from $\frac1{nb}$ by at most $2^{-m}$.
\end{lemma}
\begin{proof}
Let $Tf(x,y)$ be the mean of $f(zy^{-1},x^{-1}z)$ over $z\in G$. Let $\rho$ and $\tau$ be irreducible unitary matrix representations of $G$, equal or not equivalent, and consider the function $f(x,y)=\rho(x)_{gh}\overline{\tau(y)_{g'h'}}$. Then
\[
 f(zy^{-1},x^{-1}z)=\sum_{s,s'}\rho(z)_{gs}\,\rho(y^{-1})_{sh}\,\overline{\tau(x^{-1})_{g's'}\,\tau(z)_{s'h'}} .
\]
By the orthogonality relations of Schur, the mean over $z$ is $0$ if $\rho\ne\tau$, and for $\rho=\tau$ of dimension $d$ it is
\[
 \frac1d\,\rho(y^{-1})_{h'h}\,\overline{\rho(x^{-1})_{g'g}}=\frac1d\,\rho(x)_{gg'}\overline{\rho(y)_{hh'}} .
\]
So $T$ permutes the functions $\rho(x)_{gh}\overline{\rho(y)_{g'h'}}$, for fixed $\rho$, up to the factor $1/d$; and it vanishes on those with $\rho\ne\tau$. All these functions together form an orthogonal basis of the space of functions on $A\times B$, and those with a given $\rho$ and $\tau$ have the same norm. Hence $T$ has norm at most $\frac12$ on the space spanned by those with $\rho\ne\tau$ or $d\ge2$. The remaining ones are $\chi(\pi(x)-\pi(y))$ for the $|H|$ characters $\chi$ of $H$; they are fixed by $T$ and span the space of functions which are constant on each $\Omega_h$. On $\Omega_h$ the matrix of $T^m$, minus the matrix with all entries $\frac1{nb}$, is the restriction of $T^m$ to the orthogonal complement of the constant functions, composed with the projection. Its norm is at most $2^{-m}$, and so are its entries.
\end{proof}

\subsection{The paths}
Let $N$ be the smallest even number with $N\ge6\log_2n$, and $m=4N$. Fix the data of Lemma~\ref{lem:paths}, and choose the common colours $\lambda_l,\mu_l$ as in Section~\ref{sec:paths}. Omit the index $l$, and let $X$ be the side of $u$ and $v$ and $Y$ the other one. Choose colours $h,h',f_1,\dots,f_m$ uniformly and independently, and follow from $u$ the edges with the colours
\begin{equation}\label{eq:word}
 h,\ h',\ f_1,\dots,f_m,\ a,\ d,\ \mu,\ f_1,\dots,f_m,\ \lambda,\ h',\ h .
\end{equation}
Since $m$ is even, each of the colours $h,h',f_1,\dots,f_m$ occurs once with odd rank and once with even rank, $a$ and $\mu$ have odd rank, and $d$ and $\lambda$ have even rank. So \eqref{eq:parities} holds. But the path need not end in $v$. We say that it \emph{closes} if it does. Let $\lambda$ and $\mu$ be given, and let
\[
 u\xrightarrow{\ h\ }u'\xrightarrow{\ h'\ }U,\qquad v\xrightarrow{\ h\ }v'\xrightarrow{\ h'\ }V\xrightarrow{\ \lambda\ }W
\]
be the vertices obtained from $u$ and from $v$ along the edges with the colours indicated. The path closes if and only if its part after the colour $\mu$ leads to $W$ after the second sequence $f_1,\dots,f_m$. For $w\in X$ let
\[
 w\xrightarrow{\ a\ }w_1\xrightarrow{\ d\ }w_2\xrightarrow{\ \mu\ }w_3 .
\]
So the path closes if and only if, for some $w\in X$, the colours $f_1,\dots,f_m$ lead from $U$ to $w$, and also from $w_3$ to $W$. As $U$ and $w$ are in $X$, $w_3$ and $W$ in $Y$, this means that the chain \eqref{eq:walk}, driven by $f_1,\dots,f_m$, leads from the pair $(U,w_3)$ to the pair $(w,W)$; for $X=B$ the pairs have to be written in the opposite order.

\emph{For each $w$ both pairs belong to the same set $\Omega_{\boldsymbol\cdot}$.} The labels of two vertices joined by an edge of colour $z$ add up to $\pi(z)$. So $\pi(w_3)=\pi(\mu)-\pi(d)+\pi(a)-\pi(w)$ and $\pi(W)=\pi(\lambda)-\pi(V)$. Moreover $\pi(U)-\pi(V)=\pi(u)-\pi(v)$, and
\[
 \pi(u)-\pi(v)=(\pi(a)-\pi(x))-(\pi(d)-\pi(y))=\pi(a)-\pi(d)-\zeta=\pi(a)-\pi(d)-\pi(\lambda)+\pi(\mu)
\]
by \eqref{eq:lambdamu}. Hence $\pi(U)-\pi(w_3)=\pi(w)-\pi(W)$.

\subsection{Cutting the paths}
By Lemma~\ref{lem:gap}, for given $h,h',\lambda,\mu$ and $w$, the probability that the chain leads from $(U,w_3)$ to $(w,W)$ is $(1+O(n^{-4}))/(nb)$. For different $w$ these events are disjoint. So the path closes with probability $(1+O(n^{-4}))/b$. We compare the paths which close with the following \emph{cut experiment}. Let $0\le g\le m-N$. Choose $h,h'$ as before and $w\in X$ uniformly and independently. Then choose the colours $f_1,\dots,f_g$, and let the chain run from $(U,w_3)$ for $g$ steps. Choose $f_m,f_{m-1},\dots,f_{g+N+1}$, and let the chain run backwards from $(w,W)$ for $m-g-N$ steps. The colours $f_{g+1},\dots,f_{g+N}$ are not chosen.

Let $\mathcal A$ be an event which depends on $h,h',\lambda,\mu,w$, on the colours $f_\nu$ with $\nu\le g$ or $\nu>g+N$, and on the positions of the chain at the times $\nu\le g$ and $\nu\ge g+N$. Then, for given $\lambda$ and $\mu$,
\begin{equation}\label{eq:cut}
 \PP(\mathcal A\mid\text{the path closes})\le2\,\PP_g(\mathcal A),
\end{equation}
where $\PP_g$ refers to the cut experiment. Indeed fix $w$ and all colours mentioned. The position at the time $g$ is determined, and also the position at the time $g+N$ which is necessary for reaching $(w,W)$. Both are in the same set $\Omega_{\boldsymbol\cdot}$. So the colours $f_{g+1},\dots,f_{g+N}$ make the connection with probability $(1+O(n^{-4}))/(nb)$. Summing over $w$ instead of averaging gives a factor $n$; divide by the probability that the path closes.

In the cut experiment, for given $\lambda$ and $\mu$, \emph{each vertex of the path at a time $\nu\le g$ or $\nu\ge g+N$, and each of the vertices $u',U,v',V,W,w,w_1,w_2,w_3$, is uniformly distributed on its side}. For $u',v'$ this is due to $h$, for $U,V$ and hence $W$ to $h'$, and for $w,\dots,w_3$ to $w$; and the steps of the chain preserve the uniform distribution of each of the two vertices.

\subsection{The vertices are different}
\begin{lemma}\label{lem:simple}
Suppose that $\mu\ne d$. If the path from $u$ to $v$ is conditioned to close, then with probability $1-O(m^2/n)$ all its vertices, from $u$ to $v$, are different.
\end{lemma}
\begin{proof}
There are $O(m^2)$ pairs of vertices on the same side. For each pair we choose $g$ such that both vertices are visible in the cut experiment, that is, no time in question is strictly between $g$ and $g+N$; this is possible because $m=4N$ and only two times have to be avoided. By \eqref{eq:cut} it suffices to show that in the cut experiment the two vertices coincide with probability at most $C/n$, for given $\lambda$ and $\mu$.

First consider the vertices outside the two copies of $f_1,\dots,f_m$, or at their ends. On the side $X$ these are $u,v,U,V,w,w_2$. We have $u\ne v$, hence $U\ne V$; and $w\ne w_2$ since $a\ne d$. The vertices $U$ and $V$ are uniform given $h$, and different from the given $u$ and $v$ with probability at least $1-\frac2n$. The vertices $w$ and $w_2$ are uniform and independent of $h,h'$, that is, of the four others. On the side $Y$ we have $u',v',W,w_1,w_3$. Here $u'\ne v'$, and $w_1\ne w_3$ since $d\ne\mu$. The vertices $w_1$ and $w_3$ are uniform and independent of $u',v',W$. Given $h$, the vertex $W$ is uniform because of $h'$, and $u'$ and $v'$ are fixed; so $W\in\{u',v'\}$ has probability $\frac2n$.

Now consider a vertex reached by the chain at a time $\nu$ with $1\le\nu\le g$. Given $h,h',w$ and $f_1,\dots,f_{\nu-1}$, it is uniform because of $f_\nu$. So it coincides with one of the vertices above, or with a vertex of the chain at an earlier time, with probability $\frac1n$. The two vertices of the chain at the same time are on different sides. The same is true for the part which runs backwards, in the opposite order; and given $h,h',w$, the two parts are independent. So a vertex of the first part and one of the second coincide with probability $\frac1n$.
\end{proof}

The order of the colours in \eqref{eq:word} is important for this lemma. All three colours $a,d,\mu$ are used at $w$, which is independent of the rest, and only $\lambda$ is used at $V$. If one used $a$ at $w$ and $d,\mu,\lambda$ at $V$, then the vertex $V_2$ reached from $V$ by the colours $\lambda,\mu$ would have to be different from $U$. In a group with a small commutator subgroup this may fail with positive probability, or always: in $\Z_{n/8}\times D_8$, where $D_8$ is the dihedral group of order $8$, there are data with $k=2$ such that $U_l=V_{2,l}$ for $l=1$ or $l=2$, whatever the choices.

\subsection{Conclusion}
Choose the common colours for all pairs; then, given these colours, choose for each $l$ independently the colours $h,h',f_1,\dots,f_m$, conditioned on the event that the path from $u_l$ to $v_l$ closes. We consider the following \emph{defects}.
\begin{itemize}
\item Two common colours coincide, or one of them is one of the $a_l,d_l$. This has probability $O(k^2/n)$, as we have seen in Section~\ref{sec:paths}.
\item If this is not the case, two vertices of the same path coincide. This has probability $O(km^2/n)$ by Lemma~\ref{lem:simple}.
\item An inside vertex of a path coincides with an inside vertex of another path, or with one of the $x_l,y_l,u_l,v_l$ for some $l$. By \eqref{eq:cut}, given the common colours, each inside vertex is equal to a given vertex with probability at most $\frac2n$. The paths are independent given the common colours. So this has probability $O(k^2m^2/n)$.
\item Two of the colours $h,h',f_1,\dots,f_m$ of all paths coincide, or one of them is a common colour or one of the $a_l,d_l$. By \eqref{eq:cut}, choosing $g$ such that the colours in question are chosen in the cut experiment, this has probability $O(k^2m^2/n)$.
\end{itemize}
Altogether a defect has probability $O((\log n)^4/n)$. We condition on the event that there is no defect. Then the paths and the $e_l,f_l$ have the properties described after Lemma~\ref{lem:paths}, and (a) holds; the colours of $h,h',f_1,\dots$ are the ``others'' in \eqref{eq:parities}. Also (b) holds, because the paths have together $k(2m+8)\le C(\log n)^2$ cells.

For (c) it suffices to bound the probabilities before the last conditioning. Each inside vertex and each colour $h,h',f_\nu,\lambda_l$ is equal to a given name with probability at most $\frac2n$. There are $O(\ell)$ of them. This gives the first part of (c), and the second one, since each cell of a path contains an inside vertex. Now let $e$ be a given cell which contains none of the names $u_l,v_l,a_l,d_l$. Then it is not one of the first and last cells of the paths and not one of those with the colours $a_l$ or $d_l$. We consider the other cells of a path, in a suitable cut experiment.
\begin{itemize}
\item The cells with the colour $h'$ contain $u'$ and $v'$, respectively, which are uniform and independent of $h'$. So each of them is equal to $e$ with probability $n^{-2}$.
\item A cell with the colour $f_\nu$, $\nu\le g$, contains the vertex reached at the time $\nu-1$, which is uniform and independent of $f_\nu$. So it is equal to $e$ with probability $n^{-2}$, and similarly for $\nu>g+N$ with the vertex reached at the time $\nu$.
\item The cell with the colour $\mu$ contains $w_2$, and the one with the colour $\lambda$ contains $V$. Given the common colours these vertices are uniform in the cut experiment. So the probability that the cell is equal to $e$ is at most $\frac2n$ if $\mu$, respectively $\lambda$, is the colour of $e$, and $0$ otherwise. As $\lambda$ and $\mu$ are uniform on $C$, the probability is at most $2n^{-2}$.
\end{itemize}
Since there are $O(\ell)$ cells, (c) follows. This proves Lemma~\ref{lem:paths}, and hence Theorem~\ref{thm:completion}, for all groups.\qed

\section{Exact values and remarks}\label{sec:remarks}

\subsection{Small groups}
Table~\ref{tab:values} contains the exact values of $\dec(G)$ for the groups of order between $3$ and $9$ with $\sigma=0$. They were computed by counting the exact covers of the cells by transversals; for $n\le5$ a second program, which fills the table row by row, gave the same numbers. The other groups of these orders are $\Z_4$, $\Z_6$, $S_3$ and $\Z_8$, for which there is no transversal. These orders are much too small to be compared with Theorem~\ref{thm:count}. They show that $\dec(G)$ depends on the group, and not only on $n$. \programsplace

\begin{table}[ht]
\centering
\begin{tabular}{l r r@{\qquad\qquad}l r r}
\toprule
$G$ & transversals & $\dec(G)$ & $G$ & transversals & $\dec(G)$\\
\midrule
$\Z_3$ & $3$ & $1$ & $\Z_2^3$ & $384$ & $70\,272$\\
$\Z_2^2$ & $8$ & $2$ & $D_8$ & $384$ & $33\,408$\\
$\Z_5$ & $15$ & $3$ & $Q_8$ & $384$ & $32\,256$\\
$\Z_7$ & $133$ & $635$ & $\Z_9$ & $2025$ & $2\,049\,219$\\
$\Z_4\times\Z_2$ & $384$ & $23\,040$ & $\Z_3^2$ & $2241$ & $12\,445\,836$\\
\bottomrule
\end{tabular}
\medskip
\caption{The number of transversals and the number of partitions into transversals. $D_8$ and $Q_8$ are the dihedral group and the quaternion group of order $8$.}\label{tab:values}
\end{table}

\subsection{A test of the paths}
We also tested the construction of Section~\ref{sec:groups} on the example mentioned after Lemma~\ref{lem:simple}, for $G=\Z_{n/8}\times D_8$ and $k=2$. With $m=4$, the paths of the form \eqref{eq:word} had no defect in $28\,\%$, $80\,\%$ and $90\,\%$ of $500$ trials for $n=360$, $1800$ and $3608$, whereas the other order of the colours always had a defect. This is not used in the proofs.

\subsection{More general Latin squares}
The group structure has been used only in two ways: there are labels with \eqref{eq:label} such that every label occurs equally often in each of the three kinds of names, and the chain \eqref{eq:walk} mixes on each of the sets $\Omega_h$ (Lemma~\ref{lem:gap}). For a Latin square with labels in an abelian group $H$ having the first property, and for which the operator of the chain has norm at most $1-\eps$ on the functions with mean $0$ on every $\Omega_h$, the proof of Theorem~\ref{thm:completion} remains valid, with $n_0$ depending also on $\eps$; one takes $N\ge(6/\eps)\log n$ in Section~\ref{sec:groups}.

\subsection{Other systems of triples}
In the companion paper \cite{V} the method is extended to systems of triples with a single kind of points, for instance to the lines of the projective spaces over the field with two elements and of the affine spaces over the field with three elements. There the last cells are assigned by a simpler argument than in Section~\ref{sec:closing}, and the sizes of the classes are corrected afterwards by moving whole triples from one class to another.

\subsection{Questions}
It would be interesting to have a more precise estimate of $\dec(G)$. For the number of transversals there is a factor $|H|$, because the balance condition holds with probability about $1/|H|$ for a random choice of cells, but always for a transversal \cite{EMM}. For the same reason we expect that $\dec(G)$ contains a factor $|H|^{n-1}$. This would be a factor $\exp(O(n\log n))$, which is much too small to be seen in Theorem~\ref{thm:count}.

It would also be interesting to have a proof for all orders, or at least for $n$ in a reasonable range. For $\sigma\ne0$ and non-abelian $G$ the equality $\chi(G)=n+2$ remains open for the groups below our threshold, apart from the known cases \cite{GHM,SA}.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The results and the first proofs were found with Astra~6.3. Claude (Anthropic; the model Opus~5.6, used through Claude Code) checked and rewrote the proofs, unified and simplified them, in particular in Sections~\ref{sec:paths} and~\ref{sec:groups}, wrote the text, and wrote and ran the programs of Section~\ref{sec:remarks}. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper. The formal proof was written and audited by separate AI agents (Claude Opus~5.6 and Sonnet~5.6); the audit compared the formal statements with this text. The author directed the work.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}